\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=.96in,vmargin=.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,103}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Arbitrary algebraic degrees in the uniform Tur\'an densities of hypergraph stars},pdfauthor={Matthew Teschke}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dens}{\pi^{(k)}(r)}
\newcommand{\stargraph}{S_{r+1}^{(k,k-2)}}
\newcommand{\Stir}[2]{\genfrac{\{}{\}}{0pt}{}{#1}{#2}}
\newcommand{\perm}{\mathsf{p}}
\newcommand{\Pc}{\mathcal P}
\newcommand{\Tri}{\mathcal T}
\newcommand{\Up}{\mathcal U}
\newcommand{\Ht}{\mathcal H}
\newcommand{\Tirr}{T_{\mathrm{irr}}}
\newcommand{\hc}{\mathsf A}
\newcommand{\hh}{\mathsf H}
\newcommand{\cc}{\mathsf C}
\newcommand{\DD}{\mathsf D}
\newcommand{\olF}{\overline{\mathbb F}_p}
\newcommand{\dt}{\mathrm d_H}
\tikzset{spine/.style={font=\small,draw=ink,text=ink,line width=.65pt},
 dot/.style={circle,inner sep=0pt,minimum size=5pt,fill=ink},
 flowarc/.style={-{Stealth[length=4pt]}},
 pin/.style={circle,draw=ink,fill=white,minimum size=17pt,inner sep=1pt}}
\title{Arbitrary algebraic degrees in the uniform\\
Tur\'an densities of hypergraph stars}
\author{Matthew Teschke}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Fix $k\ge5$. For stars with a spine of $k-2$ vertices and sufficiently
many leaves, the $(k-2)$-uniform Tur\'an density has algebraic degree
exactly $k-1$ for an even number of leaves and is rational for an odd
number. The odd-leaf conclusion is Theorem~A of the parity paper
(hexagon:2612.09486v1). Its Theorem~B settled the cubic case $k=4$.

For all sufficiently large even leaf counts we classify the $2^{k-3}$
optimal weighted palettes up to relabeling and splitting colors.
Each pairs all but three colors and chooses directions around a
three-cycle on the rest. For $t+4$ leaves they give the same function
$G_{k,t}$ of one weight ratio. Its unique maximizer and maximum generate the
same field of degree $k-1$ beyond an explicit arithmetic threshold.
For $k=4,5,6,8,10,11,12,16$ and all $k=2^a+1$ with $a\ge2$, this holds
for every even $t\ge2$. Identifying the maximum with the unrestricted
density still requires sufficiently many leaves.
\end{abstract}

\section{Introduction}
Fix $k\ge5$ and join a spine of $k-2$ vertices to every pair of
leaves. For sufficiently many leaves, the density has degree $k-1$
when the leaf count is even. Adding one leaf makes it rational
again by the parity theorem~\cite[Theorem~A]{prior}. For instance,
a four-vertex spine gives alternating quintic and rational values.

Write $\stargraph$ for this star with $r+1$ leaves and spine size $k-2$.
A $k$-graph avoids it precisely when the link graph of every
$(k-2)$-set is $K_{r+1}$-free. For a $(k-2)$-graph $J$ let $K_k(J)$
be the collection of $k$-sets all of whose $(k-2)$-subsets belong
to $J$. The \emph{$(k-2)$-uniform Tur\'an density} $\pi_{k-2}(F)$
is the supremum of $\lambda\in[0,1]$ such that for every $\mu>0$
there are arbitrarily large $F$-free $k$-graphs $\Ht$ on $N$ vertices
satisfying
\[
 |E(\Ht)\cap K_k(J)|\ge \lambda |K_k(J)|-\mu N^k
\]
for every $J$ on the same vertices. Throughout we use
\[
 \dens=\pi_{k-2}(\stargraph),\qquad
 d=k-1,\quad m_2=\binom{k}{2},\quad b=\binom{k}{4},\quad q=1/r .
\]
Each color has $d$ labels for the $m_2$ pair tests. The critical equation also has degree $d$.

\subsection{What was known}
Reiher, R\"odl and Schacht~\cite{RRS} proved $\pi^{(k)}(2)=2^{1-k}$
for three leaves. For a one-vertex spine, $\pi^{(3)}(r)=1-3q+3q^2$.
Lamaison and Wu~\cite{LW} proved it for
$r+1\ge48$, Lin and Zhou~\cite{LZ} for $r+1\ge9$, and
Teschke~\cite{stars} for $4\le r+1\le8$.

At higher uniformities a fourth position makes it possible to
compare the two ends of a path of three failed tests. The cost of
that comparison depends on parity.

Following~\cite{prior}, expand $A(z)^{s/2}$ at zero with constant term one and put
\[
 A(z)=2e^z-1,\qquad F_j(s)=j![z^j]A(z)^{s/2},\qquad H_k(r)=q^k F_k(r).
\]
For fixed $k\ge4$, Theorem~A of~\cite{prior} gives $\dens\le H_k(r)$
for large $r$, with equality exactly at even $r$. For odd $r$ it gives
\[
 \dens=H_k(r)-3bq^4+O_k(q^5).
\]
For odd $r\ge5$ put $t=r-3$. Pair $t$ colors and put the other
three on a cycle. If each cycle color has $x$ times the weight of a
paired color, the density of the construction in~\cite{prior} is
\begin{equation}\label{eq:G}
 G_{k,t}(x)=\frac{N(t,x)}{(t+3x)^k},\qquad
 N(t,x)=k![z^k]A(z)^{t/2}(1+3xz e^{xz}).
\end{equation}
Theorem~B of~\cite{prior} identifies $\pi^{(4)}(r)$ with the maximum
of $G_{4,t}$ for odd $r\ge10^8$, proves that this maximum is a cubic irrational
and classifies two optimal supports. The fourth-order deficit alone
does not locate the optimum. The improvement over equal weights
first appears at order $q^6$.

There is a separate existence result for high degrees. Kr\'al',
Ku\v cer\'ak, Lamaison and Tardos~\cite[Theorem~22]{KKLT} attribute
to Lamaison and Wu the existence, for every $D_0$, of a single
$3$-graph whose uniform density has degree at least $D_0$.
This is distinct from their large-star theorem~\cite{LW}.
King, Piga, Sales and Sch\"ulke~\cite[Theorem~1.1]{KPSS} realize
palette Lagrangians, including irrational values, by finite forbidden
families of $3$-graphs. Li and Liu~\cite[Theorem~1.4]{LL} study
the spectrum for families under the $(k-2)$-uniform condition,
including algebraicity in the interval $[0,4k^{-k}]$.
Here we specify the forbidden graph in advance and compute the exact
degree for every sufficiently large order of the indicated parity.

\subsection{The optimizers and their degree}
A weighted palette is a finite probability space of colors together
with a set of allowed ordered $k$-tuples. Its density is the probability
that $k$ independent draws give an allowed tuple. We define avoidance
in Section~\ref{sec:palette}. A blow-up splits each color into positive-weight
copies of the same total weight and takes the full inverse image of the
allowed set.

For odd $r\ge5$ let $\perm$ permute $[r]$ in $t/2$ transpositions and one
three-cycle. Take
\[
 s_1=1,\qquad s_2,\ldots,s_{d-1}\in\{1,-1\},\qquad
 a_i=\sum_{\ell<i}s_\ell,\qquad L_i(c)=\perm^{a_i}(c)\quad(1\le i\le d).
\]
The \emph{sign palette} (Figure~\ref{fig:signs}) admits precisely the words satisfying
\begin{equation}\label{eq:test}
 L_{j-1}(X_i)\ne L_i(X_j)\qquad (1\le i<j\le k).
\end{equation}
Give each paired color mass $u=1/(t+3x)$ and each three-cycle color
mass $v=xu$. For every $k\ge4$ and every even $t\ge2$,
$G_{k,t}$ has a unique positive critical point $x_*\in(0,1)$.
It is the unique maximizer on $[0,\infty)$
(Proposition~\ref{prop:positive}).

\begin{theorem}[Optimality and classification]\label{thm:A}
For each fixed $k\ge4$ and every sufficiently large odd $r$,
\[
 \dens=G_{k,r-3}(x_*),\qquad [\Q(\dens):\Q]=k-1.
\]
After deletion of zero-weight colors, the finite optimal weighted
palettes avoiding $\stargraph$ are exactly the blow-ups of the
$2^{k-3}$ sign palettes at $x_*$, up to simultaneous color relabeling.
No two of these $r$-color palettes are related by a color relabeling.
\end{theorem}

\paragraph{Reversal.}
Reversing word positions also preserves colorability, by reversing
the vertex order. It reverses and negates the steps in~\eqref{eq:test}.
Normalizing the first step again gives $s\mapsto s_n\operatorname{rev}(s)$
for $n=k-2$. The fixed strings are palindromes or satisfy
$s_i=-s_{n+1-i}$. For odd $n$ only palindromes occur, with
$(n-1)/2$ free signs. For even $n$ each type has $n/2-1$ free signs.
Thus there are $2^{\lfloor n/2\rfloor}$ fixed strings and
$2^{k-4}+2^{\lfloor(k-4)/2\rfloor}$ orbits. At $k=5$ this gives
three orbits among four choices.

\begin{corollary}\label{cor:colors}
In the range of Theorem~\ref{thm:A}, the minimum number of positive
weights is $r$. No finite unweighted palette attains the density.
Along every approximating sequence of unweighted avoiding palettes
the number of colors tends to infinity.
\end{corollary}
\begin{proof}
A blow-up has at least $r$ positive weights and the original palette
has $r$. With at most $M$ equally likely colors the possible densities
belong to the finite set of rationals $j/c^k$ with $1\le c\le M$ and
$0\le j\le c^k$. Its distance from $\dens$ is positive.
\end{proof}

To state the arithmetic results independently, take $t$ to be an
indeterminate and set
\begin{equation}\label{eq:der}
 P_{k,t}(x)=\frac{(t+3x)N_x(t,x)-3kN(t,x)}{3kt},\qquad
 G'_{k,t}(x)=\frac{3kt P_{k,t}(x)}{(t+3x)^{k+1}}.
\end{equation}
The quotient defining $P_{k,t}$ belongs to $\Z[t,x]$, so specialization
at zero also makes sense.

\begin{theorem}[Effective arithmetic]\label{thm:B}
For $k\ge4$, $P_{k,t}$ is irreducible of degree $d$ over $\Q(t)$.
For every integer $t\ge T(k)$, with $T(k)$ given by
\eqref{eq:threshold}, it remains irreducible over $\Q$, has exactly
one positive root $x_*$ and $G_{k,t}$ attains its unique maximum on $[0,\infty)$
there. Moreover
\[
 \Q(G_{k,t}(x_*))=\Q(x_*),\qquad [\Q(x_*):\Q]=d.
\]
\end{theorem}

\begin{theorem}[Arithmetic at every even parameter]\label{thm:C}
Let $k\in\{4,5,6,8,10,11,12,16\}$ or $k=2^a+1$ for an integer $a\ge2$.
For every even $t\ge2$, $P_{k,t}$ is irreducible over $\Q$ and
\[
 \Q(G_{k,t}(x_*))=\Q(x_*),\qquad [\Q(x_*):\Q]=k-1.
\]
For $k=5,6$ we also have $\tfrac12<x_*<1$.
\end{theorem}

\noindent
Only Theorem~\ref{thm:A} identifies the unrestricted star density.
The other two concern $G_{k,t}$ alone.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lp{.59\linewidth}@{}}
\toprule
Conclusion & Range\\
\midrule
\ref{thm:A}. Global optimality and classification &
Fixed $k\ge4$, sufficiently large odd $r$. For $k\ge5$ the
proof gives no numerical cutoff.\\[3pt]
\ref{thm:B}. Effective arithmetic of $G_{k,t}$ &
Every $k\ge4$, all integers $t\ge T(k)$. Runge's method and
the value determinant give an explicit $T(k)$.\\[3pt]
\ref{thm:C}. Arithmetic of $G_{k,t}$ without exceptions &
$k=4,5,6,8,10,11,12,16$ or $k=2^a+1$ with $a\ge2$.
Every even $t\ge2$, equivalently every odd $r\ge5$.\\
\bottomrule
\end{tabular*}
\end{center}

\paragraph{Where the new arguments enter.}
Sections~\ref{sec:palette}--\ref{sec:red} and the four-set inequality
(Lemma~\ref{lem:four}) adapt~\cite[Sections~2--7]{prior} for a
self-contained proof after the palette theorem. In each window of
four positions the two steps agree or are inverses. Propagating
this choice through overlapping windows gives $2^{k-3}$ supports.
Grouping the three four-cycle closures on each four-set excludes mass
outside them. A majority test on a single pair fails already at $k=5$.

In Part~\ref{part:degree} we prove generic irreducibility by showing
that each prime power dividing $d$ divides every factor degree.
Runge's method and a determinant give Theorem~\ref{thm:B}.
Theorem~\ref{thm:C} uses congruences and $2$-adic separation.
For $d\equiv2\pmod4$ two roots suffice.

\part{The optimal palettes}\label{part:palettes}
\section{From colors to comparisons}\label{sec:palette}
We first explain why every sign choice works. The harder converse
starts in Section~\ref{sec:red}. We include the reduction and parity
estimates from~\cite[Sections~2--7]{prior} in the form needed here,
so that the only hypergraph theorem we require is the palette theorem.

\subsection{Gaps and shared faces}
A palette $(\Omega,\Pc)$ with $\varnothing\ne\Omega$ finite and
$\Pc\subseteq\Omega^k$ colors a $k$-graph if there is an order on
its vertices and a coloring of its $(k-1)$-sets such that every edge
gives a word in $\Pc$. We list faces in order of deletion of the
$k$th through the first vertex. Reversing the vertex order recovers
the convention of Lin, Sun, Wang and Zhou~\cite[Definitions~1.2--1.3]{LSWZ}.
A palette \emph{avoids} a graph if it does not color it. By
\cite[Theorem~1.4]{LSWZ}, $\pi_{k-2}(F)$ is the supremum of the
unweighted densities $|\Pc|/|\Omega|^k$ over palettes avoiding $F$.
The same supremum holds with arbitrary weights. Rational weights are
simulated by blow-ups, whose colorings project to the original palette,
and real weights follow by continuity.

Order the spine. Its $d$ gaps include the two end gaps. Each leaf has
one shared face, the leaf together with the spine. Every other face
of an edge contains both leaves and belongs to just that edge. Thus
the choices needed to extend two shared colors to an allowed word are
independent for different pairs of leaves.

Make one layer of colors for each gap, numbered in reverse gap order.
For $i<j$, put an arc from $(j-1,c)$ to $(i,c')$ if $c,c'$ occur in
positions $i,j$ of some allowed word. Include the reverse arc between
different layers. Indeed, leaves in forward gaps $g\le h$ have vertex positions $g,h+1$
on their edge; their shared faces omit the opposite leaf ($h+1$ and $g$)
and thus appear in word positions $k-h,k+1-g$. This accounts for every layer block once,
including each directed internal block.

\begin{lemma}\label{lem:list}
Avoidance of $\stargraph$ is equivalent to the absence of loops and
of lists of $r+1$ distinct layer vertices with every forward arc present.
\end{lemma}
\begin{proof}
A coloring supplies such a list in leaf order unless a layer vertex
repeats, giving a loop. A loop alone permits all leaves at that vertex.
Otherwise sort a forbidden list by forward gap order, keeping the order
within gaps. Cross arcs are symmetric. Extend each leaf pair separately
as above.
\end{proof}

We may optimize over all digraphs satisfying this condition and cross
symmetry. Take every word passing all arc tests. This enlarges the
original palette and its projections use only prescribed arcs.
In particular assign a label in $[r]$ to each layer vertex and put
arcs precisely between different labels. A list would need $r+1$
different labels. This gives~\eqref{eq:test} with arbitrary label
maps. Equivalently we draw independently from one probability law
on $[r]^d$ at all $k$ positions. There is no independence requirement
on the $d$ coordinates of one draw. Call this a \emph{label law}.

\subsection{Counting all the sign choices}\label{sec:count}
Write \emph{miss} for a failed arc test. For the sign construction
extend the signs by an arbitrary $s_d=\pm1$ and put $a_k=a_d+s_d$.
After the weight-preserving change $Y_i=\perm^{-a_i}(X_i)$ a miss becomes
\begin{equation}\label{eq:miss}
 Y_j=\perm^{-s_{j-1}}(Y_i)\qquad(i<j).
\end{equation}
Only the later position chooses the direction. Three simultaneous
misses on a triangle would make its two earliest letters equal,
contradicting their own miss. On four ordered positions let $\sigma,\tau$
be the signs attached to the second and third positions in~\eqref{eq:miss}.
Following the three cycles and subtracting exponents on backward steps
gives, up to sign,
\begin{equation}\label{eq:sums}
 \sigma+\tau,\qquad \sigma-\tau,\qquad 0 .
\end{equation}
Every cycle returns to the starting state in a transposition.
Exactly two do so on the triple.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[spine]
 \node at (1.4,3.05) {Paired colors};
 \node at (4.9,3.05) {Triple};
 \foreach \y/\lab in {2.14/{+},.66/{-}}{
  \node at (.1,\y) {$\lab$};
  \node[pin] (a) at (.97,\y) {$a$};
  \node[pin] (b) at (2.34,\y) {$b$};
  \draw[{Stealth[length=4pt]}-{Stealth[length=4pt]}] (a)--(b);
  \node[pin] (c) at (4.06,\y-.25) {$0$};
  \node[pin] (e) at (4.9,\y+.36) {$1$};
  \node[pin] (f) at (5.74,\y-.25) {$2$};
  \ifdim\y pt>1pt
   \draw[flowarc] (c)--(e); \draw[flowarc] (e)--(f); \draw[flowarc] (f)--(c);
  \else
   \draw[flowarc] (e)--(c); \draw[flowarc] (f)--(e); \draw[flowarc] (c)--(f);
  \fi}
 \draw[ink!30] (6.53,.02)--(6.53,3.32);
 \node at (9.05,3.05) {Steps for $k=5$};
 \node at (12.5,3.05) {Exponents};
 \foreach \y/\sig/\vec in {2.37/{+\, +\, +}/{0,1,2,3},1.69/{+\, +\, -}/{0,1,2,1},
  1.01/{+\, -\, +}/{0,1,0,1},.33/{+\, -\, -}/{0,1,0,-1}}{
   \node at (9.05,\y) {$\sig$};
   \draw[flowarc,ink!60] (10.12,\y)--(10.92,\y);
   \node at (12.5,\y) {$(\vec)$};}
\end{tikzpicture}
\caption{Reversing a step changes just three images. Normalize the first
step to $\perm$. Its direction relative to each later step distinguishes
the four palettes on the right. Either direction leaves the same
number of continuations for a successful word.}\label{fig:signs}
\end{figure}

\begin{lemma}\label{lem:count}
All the sign palettes have density $G_{k,t}(x)$. For $r\ge k$
their allowed word sets distinguish every sign sequence up to
simultaneous color relabeling.
\end{lemma}
\begin{proof}
Different cycles of $\perm$ do not interact. On any $j\ge1$ positions in
one pair, the transformed letters must be constant, giving two words.
On the triple there are three first letters. While only one letter has
appeared we can repeat it or switch in exactly one way. Once two have
appeared their forbidden translate leaves just one choice, itself one
of those two. Choosing the first switch or never switching gives $3j$
words. The exponential generating functions are therefore $A(z)$ per
pair and $1+3xz e^{xz}$ for the triple. Distributing positions gives
\[
 N(t,x)=F_k(t)+\sum_{j=1}^k 3j\binom{k}{j}x^jF_{k-j}(t).
\]

Every prescribed pair passing its test extends to a word. At each
unfilled position each earlier assignment forbids one color, leaving
a choice since $r\ge k$. Thus the complement of the projection on
positions $i,i+2$ is exactly the graph of $\perm^{s_i}$. The first such
map recovers $\perm$ and comparison on the triple recovers every sign.
Simultaneous conjugation preserves these comparisons. Also the
projection on positions $1,2$ forbids precisely equality, so distinct
colors cannot be copies of one another. In a blow-up this same missing
relation recovers the copy classes.
\end{proof}

A useful comparison works even when $r<k$. It illustrates the
difference between a random choice of permutations and an arbitrary
joint law.

\begin{lemma}[Permutation mixtures]\label{lem:binary}
On the triple one may sample a tuple of permutations and apply them
coordinatewise to an independent uniform state. With the paired part
unchanged, no mixture of this kind increases the density.
\end{lemma}
\begin{proof}
Condition on the triple positions and their permutation tuples. Each
miss prescribes a bijection between states. On $j\ge1$ such positions
fix the first state. Each other position has two choices. On any pair
at least one binary pattern is forbidden, since a bijection takes a
two-set to a two-set and any two such sets intersect.

A family of binary strings of length $\ell$ omitting a pattern on every
pair has size at most $\ell+1$. The empty string starts the induction.
Project away the last coordinate. At most one projected word has both
lifts, since two such words would exhibit all four patterns on the last
coordinate and one where they differ. Apply induction to the projection.
Here $\ell=j-1$, so at most $3j$ words survive, as required.
\end{proof}

\subsection{The size of the weight change}
We record the estimates of~\cite[Section~3]{prior} that determine the
scale of the local argument. As $r$ tends to infinity through odd orders,
\begin{align}
 H_k(r)-G_{k,t}(1)&=3bq^4+O_k(q^5),\label{eq:deficit}\\
 x_*&=1-cq^2+O_k(q^3),\qquad
 c=\frac{2b}{m_2}=\frac{(k-2)(k-3)}6,\label{eq:weight}\\
 u-v&=cq^3+O_k(q^4),\qquad u,v=q+O_k(q^3).\nonumber
\end{align}
Hereafter the weights $u,v$ in Part~\ref{part:palettes} are taken at $x_*$. Existence
and uniqueness for large $t$ follow independently from the coefficient
signs in Section~\ref{sec:normal}.

Indeed $A(z)^{3/2}-(1+3ze^z)$ starts with $3z^4/4!$.
Multiplication by $A(z)^{t/2}$ proves~\eqref{eq:deficit}. Replacing
the triple factor in~\eqref{eq:G} by $A(xz)^{3/2}$ gives derivative
zero at one, since the numerator derivative there is $3kF_k(r)/r$.
Differentiating the subtracted difference gives
$G'(1)=-12bq^4+O_k(q^5)$. On bounded $x$, expansion of~\eqref{eq:G}
gives
\[
 G_{k,t}(x)=1-\frac{m_2}{t}
 +\frac{\binom{m_2}{2}+6m_2x-3m_2x^2}{t^2}+O_k(t^{-3}),
\]
also after up to two differentiations, by the finite numerator and
binomial series. Thus $G''=-6m_2q^2+O_k(q^3)$ near one.
The derivative changes sign between $1-2cq^2$ and one. The mean
value theorem gives~\eqref{eq:weight}, and Taylor expansion gives
$G(x_*)-G(1)=12b^2q^6/m_2+O_k(q^7)$.

\section{Why a maximizing palette has a common label law}\label{sec:red}
We give the large-order argument of~\cite[Sections~4--6]{prior}.
First cap the number of colors by any integer $M\ge r$ and maximize
the success probability $\rho$ over the digraphs of Lemma~\ref{lem:list}
and their weight vectors. A maximum exists by finiteness and compactness.
Discard zero weights. All estimates below are uniform in $M$, with
$k$ fixed. We work along an arbitrary sequence of such maxima as odd
$r$ tends to infinity.

For a graph $H$ on the $k$ positions write $p_z(H)$ for the probability
that all its edges miss under the current law $z$, suppressing $z$
when convenient. Put
\begin{align*}
 E&=\sum_e p_z(e)-m_2q,\qquad
 \Tri=\sum_{\Delta\cong K_3}p_z(\Delta),\\
 \Up&=\sum_{C\cong C_4}\left(\tfrac14\sum_{e\in C}p_z(C-e)-p_z(C)\right).
\end{align*}
Each edge set occurs once. Thus $4\Up$ counts, in expectation, paths
of three misses whose ends pass their comparison.

\subsection{Conditional probabilities and forests}
\begin{lemma}\label{lem:cond}
At a capped maximum $E\ge0$, $|p_z(e)-q|=O_k(E)$ for every edge,
and every conditional miss probability $g$ given one endpoint is at
most $km_2q$. Summing over both endpoints of all tests gives
$\sum_g\E(g-q)^2=O_k(qE)$.
\end{lemma}
\begin{proof}
The uniform sign construction has mean $q$ at each test, so
$1-\rho\le m_2q$. The weight derivatives are equal on the support by
transfer of mass. Each is the sum of $k$ conditional success
probabilities and equals $k\rho$ by averaging. The sum of conditional
failures bounds any $g$.

Let $W$ be the missing-arc matrix averaged with its transpose. For
any nonnegative masses on all layer vertices its quadratic form is
at least $q$ times squared total mass. In a random order keep each
forward arc as an undirected edge. The resulting graph has clique
number at most $r$. Merge nonadjacent vertices onto the one of larger
neighbor mass until a clique remains. Edge mass cannot decrease, and
the missing mass on the clique is at least the asserted bound by
Cauchy--Schwarz. Average over orders.

Write the internal and cross miss means as $q+A_i$ and $q+C_{ij}$.
Testing the inequality on one layer, two layers and all layers, each
with the color law, gives
\[
 A_i\ge0,\qquad B_{ij}:=A_i+A_j+2C_{ij}\ge0,\qquad
 2E\ge\sum_i A_i.
\]
Since $\sum_{i<j}B_{ij}=2E+(d-3)\sum_i A_i$, the mean bounds follow.

In layer $i$ give colors independent exponential clocks of rates their
weights $w_a$. Select a color if it rings first among its outgoing
misses, including itself. Its selection probability is $w_a/g(a)$.
Later selected colors point to all earlier ones, giving a list of
size at most $r$. The incoming version works in reverse. Hence
$\E(1/g)\le r$ and
$\E((g-q)^2/g)\le A_i$. The conditional cap gives the internal
variance bound.

On two layers use the color weights on each, and view
$W$ as a kernel with this measure. Let $J$ be the all-ones kernel,
$f=(W-qJ)\ind$ and $B=2km_2q$. The row masses of $W$ are at most
$B$, so $\ind-f/B\ge0$ and
$\langle f,(W-qJ)f\rangle\le B\|f\|_2^2$ by symmetry and
$2uv\le u^2+v^2$. Applying the quadratic inequality to the modified
weights gives $0\le B_{ij}-\|f\|_2^2/B$. Subtract the average of the
two internal deviations in each layer from $f$ to obtain the cross
deviation. The internal bounds now finish the proof.
\end{proof}

\begin{lemma}[Forest comparison]\label{lem:forest}
For a forest $H$ of $s\ge2$ edges at a capped maximum,
\[
 p_z(H)=q^s+O_k(q^{s-1}E),\qquad
 H_k(r)-\rho=E+\Tri+\Up+O_k\bigl(q(E+\Tri+\Up)\bigr).
\]
\end{lemma}
\begin{proof}
Expand each miss indicator $M_e$ as $q+(M_e-q)$. One centered
factor uses the mean estimate. With $j\ge2$ centered factors, integrate
two leaves on distinct edges of their forest. The resulting product
of conditional deviations is bounded in absolute value by half the
sum of their squares. For each square prune the remaining edges
toward its vertex and arbitrary roots elsewhere. Each integration
costs $O_k(q)$ since $\E(|M_e-q|\mid X_i)\le g(X_i)+q$.
Lemma~\ref{lem:cond} gives $O_k(q^{j-1}E)$ before the untouched
powers of $q$.

Order the tests, and scan any edge set greedily, keeping an edge if
it makes no cycle. The sets giving forest $H$ are exactly the interval
from $H$ to $H\cup B(H)$, where $B(H)$ comprises nonforest edges
larger than every edge of their path in $H$ and with such a path.
Inclusion-exclusion therefore sums
\[
 (-1)^{|H|}\E\biggl[\prod_{e\in H} M_e
                    \prod_{e\in B(H)}(1-M_e)\biggr]
\]
over forests, writing $|H|$ for the number of edges.
For even order with all colors paired, the expectation is
$\beta(H)q^{|H|}$, where $\beta(H)$ is zero if some rejected edge
has an odd-length path and one otherwise. Indeed misses alternate
letters on each tree in the transformed variables. The signed sum
of these reference terms equals $H_k(r)$ at every even order and
hence identically as a polynomial in $q$. Replacing $q^{|H|}$ by
$p_z(H)$ changes the sum by $-E+O_k(qE)$.

It remains to replace $\beta(H)$ by the actual rejection constraints.
Average over orders. At two edges the correction is $-\Tri$, each
triangle being represented by its two earliest edges. At three edges
a path of length three contributes $-p_z(C-e)+p_z(C)$ when its
closing edge $e$ is last on $C$. This averages to $-\Up$.
Constraints across paths of length two at this rank cost
$O_k(q\Tri)$, since they require a triangle and an additional edge
with a fresh endpoint.

For $s\ge4$, on the event of the forest misses, the correction vanishes
if the miss graph inside each component is complete bipartite.
Otherwise there is a triangle or an unclosed simple path of length
three. Indeed closure would shorten a shortest odd cycle of length
at least five, and in a bipartite component it shortens any odd
path of length at least three. Contract the $j=3$ or $4$ witness
vertices in their forest component and take a spanning forest of the
result. It requires $s-j+1$ further edges. Conditional on the witness,
expose away from it and from one free root per other component.
The cost is $O_k(q^{s-j+1})$ times the witness probability. Summing
over the bounded number of choices gives $O_k(q(\Tri+\Up))$.
\end{proof}

By~\eqref{eq:deficit}, comparison with the uniform construction gives
\begin{equation}\label{eq:initial}
 E+\Tri+\Up=O_k(q^4).
\end{equation}

\subsection{Representatives and exceptional colors}
\begin{proposition}\label{prop:label}
For all sufficiently large odd $r$ the unrestricted supremum equals
the maximum over common label laws on $[r]^d$. Every finite optimal
weighted palette on positive weights is a blow-up of such an optimal
law with the full set of words passing~\eqref{eq:test}.
\end{proposition}
\begin{proof}
We show that every capped maximum can be completed to a label law
once $r$ is large, uniformly in the cap. If no common threshold
existed, we could choose odd $r_n\to\infty$, a failing cap
$M_n\ge r_n$ and a capped maximum admitting no such completion at
each step. Work along this sequence, suppressing $n$. We match
representative lists and then change one layer vertex at a time to
control even the lightest colors.

\paragraph{Matching lists.}
Sample independent outgoing clock lists as in Lemma~\ref{lem:cond}.
The intensity $\sigma_i(a)=w_a/g(a)$ has total mass between
$1/(q+A_i)$ and $r$. The probability of a short list is at most
its expected shortfall, $O_k(q^2)$. Also
\[
 \|\sigma_i-w/q\|_1\le q^{-1}
 \sqrt{\E((g-q)^2/g)\,\E(1/g)}=O_k(\sqrt q).
\]
The expected number of cross misses between two lists is
$r+O_k(\sqrt q)$. The main term is $(q+C_{ij})/q^2$, the two
linear errors use the conditional cap divided by $q$, and the product
error is $O_k(q)$. On full lists the misses contain a perfect matching
by Hall's theorem~\cite{Hall}. Otherwise a deficient set and the
complement of its neighborhood together form a list longer than $r$.
Subtracting $r$ times the probability of fullness leaves expected
excess $o(1)$ on full lists. With probability $1-o(1)$ every pair
of lists has exactly a matching of misses. The matchings agree,
since two mates of one vertex could otherwise join the other $r-1$
vertices of its list. Give mates a common index in $[r]$.

Each vertex misses at least one member of any full foreign list.
Averaged over the vertex and the random list, the number of misses
is $(q+C_{ij})/q+O_k(q^{3/2})=1+O_k(q^{3/2})$ by the intensity
estimate. Subtract the probability of fullness and sum over layers.
We may therefore fix matched lists with total weight $O_k(q^{3/2})$
of \emph{exceptional} vertices, those with multiple misses to some
foreign list.

\paragraph{Good vertices.}
A nonexceptional vertex misses the same index on every foreign list.
If two indices differed, replace the missed representative in one
list by its mate in the other to get $r$ compatible neighbors.
Two good vertices of one index cannot have an arc, using the other
$r-1$ representatives in a layer foreign to both, possible since
$d\ge3$. For good masses $g_{ia}$ by layer and index,
\[
 \sum_a g_{ia}=1-o(q),\qquad \sum_a g_{ia}^2\le q+O_k(q^4),
 \qquad \sum_a(g_{ia}-q)^2=o(q^2).
\]
Thus $g_{ia}=q+o(q)$ uniformly. Expanding about $q$ and using
Cauchy--Schwarz gives $\sum_a g_{ia}g_{ja}=q+o(q^2)$.
Consequently the total missing mass between different good indices,
summed over all ordered blocks including internal ones, is $o(q^2)$.

\paragraph{A change at one vertex.}
For a layer vertex $v_0$ let $S(v_0)$ sum its two internal and $d-1$
cross conditional miss probabilities. Its layer mean is
$kq+O_k(q^4)$. If $v_0$ has weight $w=o(q)$ and exceeds the mean,
choose a vertex $v_1$ in the same layer with at most the mean sum.
Copy the arcs of $v_1$ onto $v_0$, leaving the two nonadjacent.
All color weights stay fixed. A list can use at most one copy, so
admissibility is preserved. The copied cross neighborhoods have
exactly their old masses. In each internal direction the new miss
set is the old one of $v_1$ with $v_0$ added if necessary. Thus
\[
 S_{\rm new}(v_0)\le S_{\rm old}(v_1)+2w
 \le kq+O_k(q^4)+2w .
\]
Both internal directions enter the change in total mean misses,
which is $w(S_{\rm new}(v_0)-S_{\rm old}(v_0))$ since the loop
is unchanged.

The change in $\rho+\sum_e p_z(e)$ is $O_k(wq^2)$. Indeed telescope
each inclusion-exclusion term with at least two edges. A changed test
requires the specified vertex and an old or new miss, at cost $O_k(wq)$.
Another test has a fresh endpoint and costs $O_k(q)$, since every
new degree is at most the old cap plus $w$. By maximality,
$S_{\rm old}(v_0)\le S_{\rm new}(v_0)+O_k(q^2)\le kq+2w+O_k(q^2)$.

Hence $S(v_0)\le kq+o(q)$ for every exception. This also holds for
good vertices. Their own index accounts for $kq+o(q)$ and exceptions
contribute $o(q)$. An excess of order at least $q$ would force
$w=o(q)$ by the total $o(q^2)$ between different good indices, so
the same change rules it out.

\paragraph{Assigning every index.}
For an exception some index has good neighbor mass $o(q)$ in all
$k$ directions, uniformly. Otherwise along a subsequence choose at
each index a direction with good neighbor mass at least $\epsilon q$
for fixed $\epsilon>0$. Draw one good neighbor independently at each
index in proportion to weight. Order incoming internal neighbors
before the exception and outgoing ones after it. The probability
of any missing required arc among the draws is at most
$o(q^2)/(\epsilon q)^2=o(1)$ by the union bound, since different
index pairs use disjoint contributions to the total missing mass.
This produces a forbidden list.

Assign each exception the index just found. For every vertex this
index consumes at least $kq-o(q)$ of its sum, leaving only $o(q)$
missing to other good indices. An arc within one index would now
extend to a forbidden list by drawing common good neighbors from
each other index in a layer foreign to both endpoints. Each available
mass is $q-o(q)$ and the same union bound applies.

Complete all arcs between distinct indices. The resulting label law
cannot decrease density. This contradicts the choice of the sequence,
proving the uniform assertion for all large odd $r$. Merging
equal label vectors gives a compact simplex on $[r]^d$ and every
such law is admissible. Finally a finite optimum is a capped maximum
for a cap at least its size and $r$. Neither passing to arc tests nor
completing them can add even one word of positive weight. This proves
the assertion about blow-ups.
\end{proof}

\section{Four positions at a time}\label{sec:windows}
The global comparison leaves a budget of $3b$ in units of $q^4$.
We show that each four-set needs three units. Consecutive four-sets
also tell us which maps carry one label to the next.

\subsection{Balancing and the cost of odd order}
At a maximizing label law $z$, let $m_i$ be its $i$th coordinate
marginal. Each unordered pair of coordinates, repetitions allowed,
occurs in exactly one test. Thus with $v_i=m_i-q\ind$,
\begin{equation}\label{eq:E}
 2E=\sum_i\|v_i\|_2^2+\Big\|\sum_i v_i\Big\|_2^2 .
\end{equation}
Scale $z$ to total mass $r$ and balance one coordinate at a time by
moving surplus to deficit while keeping all other coordinates fixed.
The resulting tensor $Z$ has all one-coordinate marginals $\ind$ and
\begin{equation}\label{eq:balance}
 \|Z-z/q\|_1\le r\sum_i\|v_i\|_1\le\sqrt{2dr^3E}.
\end{equation}
For a cycle $C$, take at each participating position the pair matrix
of the symbols on the incoming and outgoing edges. The contraction
$Z_C$ is the trace of their product, summing over a common symbol on
each edge. These matrices are doubly stochastic. Before balancing the
contraction was $q^{-|C|}p_z(C)$. It changes by $O_k(\sqrt{r^3E})$,
by telescoping. Each difference has entrywise sum norm at most
\eqref{eq:balance}, and the other factors have row and column sums
at most $1+o(1)$ by~\eqref{eq:initial} and~\eqref{eq:E}.

\begin{lemma}[Four-set inequality, {\cite[Section~7]{prior}}]\label{lem:four}
For any four positions at odd order,
\[
 \sum_{C\cong C_4}(r-Z_C)+3\sum_{\Delta\cong K_3}Z_\Delta\ge3
\]
with sums restricted to these positions.
\end{lemma}
\begin{proof}
At each vertex use its three incident symbols. If any pair matrix
has sum greater than $r-1$ along a permutation, relabel to make this
the diagonal. The matrix of masses at $(i,i,j)$ has total greater than
$r-1$ and row and column sums at most one. Its support has a perfect
matching, since a deficient row set $I$ bounds the total by
$|N(I)|+r-|I|\le r-1$. Subtract a maximal positive multiple of the
corresponding tensor with one unit triple per symbol in every coordinate.
Normalize the remainder and repeat. Each subtraction removes an entry.
We obtain a convex combination of permutation tensors and possibly a
remainder with every pair assignment sum at most $r-1$.

Expand independently at the four vertices. If a remainder occurs,
each four-cycle loses at least one by pairing its matrix with the
transpose of the remaining product. Indeed any doubly stochastic
matrix is a convex combination of permutations by the same matching
subtraction. Otherwise each edge identifies two sets of states by a
bijection. Relabel states to make edges from vertex 1 identities.
Write $P_0,U_0,V_0$ for the bijections on $23,24,34$, in traversal
order. A fixed point of $P_0$ gives $Z_{123}\ge1$. Without one,
the three losses sum in Hamming distance $\dt(\sigma,\tau)=|\{i:\sigma(i)\ne\tau(i)\}|$ to
\[
 \dt(P_0^{-1},V_0)+\dt(P_0,U_0)+\dt(U_0,V_0)
 \ge\dt(P_0,P_0^{-1})\ge3,
\]
since an odd-order derangement has a cycle of length at least three.
\end{proof}

Multiply by $q^4$ and sum over four-sets. A triangle occurs $k-3$
times. The mean path probability in each summand of $\Up$ is
$q^3+O_k(q^2E)$ by Lemma~\ref{lem:forest}. Thus
\[
 \Up\ge3bq^4-3(k-3)q\Tri-O_k(q^2E+q^{5/2}\sqrt E).
\]
Using $Cq^{5/2}\sqrt E\le E/2+C^2q^5/2$, Lemma~\ref{lem:forest}
and~\eqref{eq:initial} give
$H_k-\rho\ge3bq^4+E/2+\Tri-O_k(q^5)$.
Comparison with~\eqref{eq:deficit}, followed by the forest estimate
again, yields
\begin{equation}\label{eq:strong}
 E+\Tri=O_k(q^5),\qquad \Up=3bq^4+O_k(q^5),\qquad
 m_i(a)=q+O_k(q^{5/2}).
\end{equation}
Now balancing costs $O_k(q)$. Every balanced triangle contraction is
$O_k(q)$ and all four-cycle losses sum to $3b+O_k(q)$. By
Lemma~\ref{lem:four} each four-set separately has loss $3+O_k(q)$.

\subsection{The common tensor and the two exceptional rows}
Write $W_i$ for the consecutive positions $i,i+1,i+2,i+3$.
On $W_i$ all four projected tensors
are the same marginal of $Z$ on coordinates $i,i+1,i+2$. Write
$P,Q,R$ for its first-second, second-third and first-third matrices,
respectively. With Frobenius inner products the cycle losses are
\begin{align*}
 L_1&=r-\langle PQ,R^2\rangle,\qquad
 L_2=r-\langle PR,RQ\rangle,\qquad
 L_3=r-\langle PQ,QP\rangle .
\end{align*}
For example, in local numbering the two routes from test $12$ to
test $34$ via $23$ and $14$ give $PQ$ and $R^2$. Put $L=\sum_j L_j$.
We have $L=3+o(1)$ and $\eta=\max_a\{P_{aa},Q_{aa}\}=o(1)$,
since the two consecutive triangle contractions contain the cubes
of these diagonal entries.

\begin{lemma}[Window stability]\label{lem:stable}
Under these conditions, for the assignment deficit
$\delta(B)=r-\max_\sigma\sum_a B_{a,\sigma(a)}$ over permutations,
we have $\delta(P)+\delta(Q)=o(1)$.
\end{lemma}
\begin{proof}
We give the limiting form of the argument of~\cite[Section~9]{prior}.
Reverse the three coordinates if necessary so that
$X=\delta(P)\ge Y=\delta(Q)$. Isolating any one matrix in a trace
bounds the trace by its maximum assignment, since the remaining
product is doubly stochastic. Thus $L_j\ge X$ and $X\le1+o(1)$.

\paragraph{Excluding intermediate deficits.}
Let $\alpha,\gamma$ be nearest permutations for $P,Q$ (also denoting
their matrices), and $e_i=1-P_{i,\alpha(i)}$. Then $\sum_i e_i=X$
and $e_i\le X/2$ by the mass entering column $\alpha(i)$ from
other rows. If $0<X<1$, write $P=(1-X)\alpha+XP'$.
The residual is doubly stochastic with $\delta(P')=1$, since its
matched entries are at least $1/2$ and hence row maxima. Do the
same for $Q$, ignoring any residual of weight zero.
Set $a=(1-X)(1-Y)$ and let $L'$ be $L_1+L_2$ with $P,Q$ replaced
by $\alpha,\gamma$ and $R$ unchanged. Expanding at each occurrence,
any term with a residual has loss at least one. Therefore
\[
 L_3\ge1-a^2,\qquad L_1+L_2\ge2(1-a)+aL'.
\]
Put $B=\alpha^{\mathsf T}R$. Trace rotation and transposition give
$2r-L'=\langle B+B^{\mathsf T},\alpha B\gamma^{\mathsf T}\rangle$.
For $j=\alpha^{-1}(i)$ the joint tensor gives
$B_{ii}=R_{ji}\le1-P_{ji}+Q_{ii}\le X/2+\eta$ by splitting on the
middle symbol.

Against a permutation $\sigma$, the deficit of $B+B^{\mathsf T}$
from $2r$ sums $2-B_{i,\sigma(i)}-B_{i,\sigma^{-1}(i)}$.
A cycle of length at least three costs at least its length. Otherwise
there are an odd number of fixed points. Three cost at least
$6-3X-6\eta$. A unique fixed point $i$ costs $2(1-B_{ii})$ and
the transpositions cost at least $2\sum_{j\ne i}B_{ji}$ more.
Decompose $\alpha B\gamma^{\mathsf T}$ into permutations. We obtain
\[
 L'\ge\min(3,4-2X)-6\eta,\qquad
 L\ge3+a\bigl[\min(1,2-2X)-a\bigr]-6a\eta .
\]
Since $(1-X)^2\le a\le1-X$, the excess stays positive away from both
endpoints. Every subsequential limit of $X$ is zero or one.

\paragraph{The boundary at one.}
Suppose $X\to1$. Then each $L_j\to1$. Doubly stochastic matrices
are Euclidean contractions by Jensen's inequality. Consequently
$\langle PQ,QP\rangle\le\|P\|_F^2$ and
\[
 0\le\sum_i e_i(X-2e_i)\le r-\|P\|_F^2-2X+X^2
 \le L_3-2X+X^2=o(1).
\]
The middle inequality bounds the sum of squared unmatched entries
in row $i$ by $e_i^2$. Rows with $e_i\le X/3$ carry total error
$o(1)$. Exactly two rows remain since $e_i\le X/2$ and the sum is
$X$. Call them $I$ and set $J=\alpha(I)$. For a matrix, parentheses
around two sets denote a block sum. Column balance gives
$P(I,J^c)=P(I^c,J)=o(1)$. All four entries on $I\times J$ are
$1/2+o(1)$, so $I\cap J=\varnothing$ by the diagonal bound.

Both $\|PQ\|_F^2$ and $\|QP\|_F^2$ are at most
$\|P\|_F^2\le r-X$. Their inner product is $r-1+o(1)$,
so polarization gives $\|PQ-QP\|_F=o(1)$ and
$\|PQ\|_F^2=r-1+o(1)$. Entries in rows $I$ of $PQ$ are at most
$1/2+o(1)$ by column balance of $Q$. These two rows alone use
$1-o(1)$ of the squared-norm deficit, leaving $o(1)$ outside $I$.
Apply Jensen's inequality to $(PQ)_{i,*}=\sum_jP_{ij}Q_{j,*}$
and use the column sums of $P$ to obtain
\[
 o(1)=\sum_{i\notin I}(1-\|(PQ)_{i,*}\|_2^2)
 \ \ge\ \sum_j(1-P(I,\{j\}))(1-\|Q_{j,*}\|_2^2)\ge0 .
\]
For $j\in I$ the first factor tends to one since $I\cap J=\varnothing$. Each of these rows of $Q$
has an entry $1-o(1)$, necessarily in $I$. Otherwise that row of $QP$
would have an entry $1-o(1)$, contrary to the bound on $PQ$.
Hence $(QP)(I,J)=2-o(1)$ and likewise $(PQ)(I,J)=2-o(1)$, by
comparison on just four entries. This last restriction is important
as the dimension grows.

It follows that $Q(J,J^c)=o(1)$, since $P$ sends almost all of
the two rows into $J$ and fills both columns there. The common tensor
gives $R(I,J^c)\le P(I,J^c)+Q(J,J^c)=o(1)$. Column balance and
disjointness give $R(J,J)=o(1)$, whence $R^2(I,J)=o(1)$.
Thus rows $I$ alone contribute $2-o(1)$ to $L_1$, a contradiction.
\end{proof}

\subsection{Propagating the steps}
Choose a nearest permutation $\sigma_i$ once for each adjacent pair
of label coordinates. Inside a window the tensor mass violating either
step is at most $\delta(P)+\delta(Q)=o(1)$. As each first marginal
entry is one, its entrywise distance from the unit tensor on the two
steps is $o(1)$. Telescoping the traces again, the rounded loss is
an integer equal to three. For steps $\alpha,\gamma$ in traversal
order, substitution of $R=\alpha\gamma$ gives
\[
 \dt(\alpha\gamma,1)+\dt(\alpha,\gamma)+
 \dt(\alpha\gamma,\gamma\alpha)=3.
\]
Both maps are derangements by the diagonal bound. Each positive
distance is at least two, and the third cannot be the only positive
one. Thus $\gamma=\alpha$ or $\alpha^{-1}$ and $\alpha^2$ moves
exactly three states. This forces one triple and only pairs elsewhere.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[spine]
 \foreach \x/\lab in {0/i,2.35/{i+1},4.7/{i+2},7.05/{i+3},9.4/{i+4}}{
   \node at (\x,2.85) {$\lab$};}
 \node[anchor=east] at (-.62,2.85) {Position};
 \foreach \y/\x/\lab in {2.15/0/{W_i},1.51/2.35/{W_{i+1}}}{
   \node[anchor=east] at (-.62,\y) {$\lab$};
   \draw[fill=ink!7,rounded corners=5pt] (\x-.36,\y-.23) rectangle (\x+7.41,\y+.23);
   \foreach \j in {0,...,3} \node[dot] at (\x+2.35*\j,\y) {};}
 \node[anchor=east] at (-.62,.42) {Label};
 \foreach \x/\lab in {1.175/i,3.525/{i+1},5.875/{i+2},8.225/{i+3}}
   \node[pin] (n\lab) at (\x,.42) {$\lab$};
 \draw[flowarc] (ni)--node[above] {$P$} (ni+1);
 \draw[flowarc,line width=1.1pt] (ni+1)--node[above] {$Q$} (ni+2);
 \draw[flowarc] (ni+2)--node[above] {$Q'$} (ni+3);
 \node at (2.35,-.32) {$\sigma_i$};
 \node at (4.7,-.32) {$\sigma_{i+1}$};
 \node at (7.05,-.32) {$\sigma_{i+2}$};
\end{tikzpicture}
\caption{Each window of four positions uses three label coordinates.
The bold transition is $Q$ in $W_i$ and the first matrix in $W_{i+1}$.
We round it only once. The second matrix $Q'$ of $W_{i+1}$ then
rounds to $\sigma_{i+1}$ or $\sigma_{i+1}^{-1}$.}\label{fig:window}
\end{figure}

Across the $k-3$ windows the shared step is identical
(Figure~\ref{fig:window}). Starting with $\perm=\sigma_1$ gives
$\sigma_i=\perm^{s_i}$ everywhere. For the full tensor the mass violating
at least one step is $o(1)$ by a union bound. Undoing~\eqref{eq:balance}
and the scaling, the maximizing law $z$ and the sign law $z_*$ with
these steps satisfy
\begin{equation}\label{eq:epsilon}
 \epsilon:=z([r]^d\setminus\operatorname{supp}z_*)=o(q).
\end{equation}
It remains to prove that this small mass is exactly zero.

\section{Exact optimality near a sign support}\label{sec:local}
There are two ways to lose density near the rounded law. Moving mass
among its rows changes the marginal distributions. Inserting a new
row may leave those marginals nearly intact, but it either breaks
four-cycles or creates triangles. We keep these effects on their
different scales.

Put $\xi=z-z_*$, $W=\|\xi\|_1$, $h_i=m_i(z)-m_i(z_*)$ and
$\Lambda^2=\sum_i\|h_i\|_2^2$. By~\eqref{eq:weight} and~\eqref{eq:strong},
$\Lambda=O_k(q^{5/2})$ (there are only three exceptional labels per
coordinate, and $u-q=O_k(q^4)$). The support is a graph over the first
coordinate, so
\begin{equation}\label{eq:W}
 W\le\|h_1\|_1+2\epsilon\le\sqrt r\,\Lambda+2\epsilon=o(q).
\end{equation}
In particular each support atom of $z_*$ has mass at least $q/2$
in $z$ for large $r$.

\subsection{Keeping all triangle-free terms}
Write
\[
 \Phi(z)=\sum_{H\text{ triangle-free on }[k]}(-1)^{|H|}p_z(H).
\]
Each probability is extended homogeneously, with one factor of $z$
per position including isolates. This retains every rank of the
triangle-free part of inclusion-exclusion. On the sign support
$\Phi=\rho$ by~\eqref{eq:miss}. At $z$ we have
\begin{equation}\label{eq:tri}
 \rho(z)\le\Phi(z)-\tfrac12\Tri(z).
\end{equation}
Indeed the bare triangles occur with sign minus. For any strict
supergraph choose a triangle and one extra edge. Since there is no
unused edge inside the triangle, the extra edge has a fresh endpoint.
Expose all other positions. The fresh draw must match one prescribed
label, at cost at most $2q$ by~\eqref{eq:strong}. Summing the absolute
errors over at most $2^{m_2}$ graphs costs $O_k(q)\Tri(z)$.

The derivatives of $\Phi$ at $z_*$ are constant on the support, say
$\lambda$. Symmetries commuting with $\perm$ are transitive separately
on the paired colors and the triple. Stationarity in $x$, which
transfers nonzero mass between the two classes, equates the two
derivatives.

\subsection{Why three cycles must be counted together}
Call an inserted label vector $\alpha$ a \emph{tag}. To compute
$\partial_\alpha\Phi(z_*)$, place it at each possible root position
and draw the other letters from $z_*$. A group consists of a root
and three of its neighbors, equivalently three tag coordinates. Of
the three four-cycles on these positions let $f$ count those in which
the required misses cannot all occur. Let $a$ count the selected tag
coordinates in the triple.

\begin{lemma}[Grouped derivative]\label{lem:group}
Uniformly in the tag,
\[
 \lambda-\partial_\alpha\Phi(z_*)=
 q^3\sum_{\rm groups}(f-a/3)+O_k(q^4).
\]
\end{lemma}
\begin{proof}
Compare with a paired support tag. Isolated roots cancel. If $j$
tag coordinates are in the triple, the single-edge terms gain
$kj(u-v)$, because every coordinate is used once at each insertion.
Rank means the number of edges in a spanning forest. At rank at
least four a rooted probability is $O_k(q^4)$ by exposing new vertices
outward along a forest, with a free first draw in unrooted components.
For forests of ranks two and three each new constrained state is
unique, of weight $u$ or $v$. Unrooted components are unchanged,
so the variation is $O_k(q|u-v|)=O_k(q^4)$.

The remaining graphs are four-cycles, with positive sign. From
one incident symbol follow the path through the other three positions.
Each state is determined. The last equality either fails or gives
a contribution $q^3+O_k(q^5)$. For the paired reference every cycle
closes. Thus the loss is $q^3\sum f-kj(u-v)+O_k(q^4)$.
Each selected coordinate occurs in $\binom{d-1}{2}$ groups at each
root and $\binom{d-1}{2}/3=c$. Apply~\eqref{eq:weight}.
\end{proof}

For example take $k=5$, $s=(+,-,+)$ and a triple support tag.
Fix its first and fourth coordinates as the two incident symbols.
There are five roots and two choices of intermediate neighbor.
For intermediate coordinates $2,3$, respectively, the closure
indicators in increasing root order are
\[
 (1,0),\ (0,1),\ (0,0),\ (1,0),\ (0,1).
\]
These follow by reading the exponents $(0,1,0,1)$ along the path,
adding outgoing minus incoming exponents at each ordinary vertex.
Thus even a support tag can lose six of ten comparisons for one pair.
Within a group it loses exactly one of three.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[spine]
 \node at (3.92,3.53) {One group, three choices of incident pair};
 \foreach \x/\lab/\edges in {0/{(1,2)\ \text{fails}}/{A/B,B/D,D/C,C/A},
    2.85/{(1,3)\ \text{closes}}/{A/B,B/C,C/D,D/A},5.7/{(2,3)\ \text{closes}}/{A/C,C/B,B/D,D/A}}{
  \begin{scope}[shift={(\x,0)}]
   \node[pin,fill=ink!14] (A) at (.3,2.62) {$*$};
   \node[pin] (B) at (1.92,2.62) {$1$};
   \node[pin] (C) at (.3,1.04) {$2$};
   \node[pin] (D) at (1.92,1.04) {$3$};
   \foreach \i/\j in \edges {\draw[preaction={draw=white,line width=2.7pt}] (\i)--(\j);}
   \node at (1.11,.39) {$\lab$};
  \end{scope}}
 \draw[ink!30] (8.47,-.57)--(8.47,3.84);
 \node at (3.92,-.28) {Pair $(1,4)$ closes $4$ of its $10$ cycles};
 \node at (11.72,-.28) {One witness if $d_i\ne d_j$};
 \node at (11.72,3.53) {Two possible triangle witnesses};
 \foreach \x/\id/\cond in {9.01/1/{d_i=\perm^{s_i}d_j},12.15/2/{d_j=\perm^{s_i}d_i}}{
  \begin{scope}[shift={(\x,0)}]
   \node[pin] (T) at (1.07,2.66) {$j+1$};
   \ifnum\id=1
     \node[pin,fill=ink!14] (U) at (.08,1.04) {$i$};
     \node[pin] (V) at (2.06,1.04) {$i+1$};
   \else
     \node[pin] (U) at (.08,1.04) {$i$};
     \node[pin,fill=ink!14] (V) at (2.06,1.04) {$i+1$};
   \fi
   \draw (U)--(T); \draw (T)--(V); \draw (U)--(V);
   \node at (1.07,.33) {$\cond$};
  \end{scope}}
\end{tikzpicture}
\caption{The shaded vertex carries the tag. Left, for $k=5$ and
$(+,-,+)$ take root position 1 and tag coordinates $1,2,3$ on a triple
support row. The excess is $f-a/3=1-3/3=0$. Right, unequal decoded
triple symbols force a triangle of misses at one of the two roots.}\label{fig:group}
\end{figure}

\subsection{Tags that create triangles}
Decode the tag by $d_i=\perm^{-a_i}(\alpha_i)$. It belongs to the support
precisely when all decoded symbols agree. Call it \emph{bad} if two
decoded triple symbols differ, and let $\epsilon_{\rm bad}$ be the
total mass of bad tags in $z$.

\begin{lemma}\label{lem:witness}
We have $\Tri(z)\ge(q/2)^2\epsilon_{\rm bad}$. For every other tag
each group has $f-a/3\ge0$, and off the support the sum is at least one.
\end{lemma}
\begin{proof}
For unequal triple symbols at $i<j$, consider positions $i,i+1,j+1$.
With root $i$, the two incident misses prescribe ordinary states
$d_i,\perm^{a_j-a_i}d_j$ at the other positions. Their comparison misses
if $d_i=\perm^{s_i}d_j$. With root $i+1$ the states at $i,j+1$ are
$d_i,\perm^{a_j-a_{i+1}}d_j$ and the condition is $d_j=\perm^{s_i}d_i$.
For distinct elements of a three-cycle exactly one condition holds
(Figure~\ref{fig:group}).
Fix one witness per bad tag. For each triangle the events are disjoint,
since exactly one position is off support and specifies the tag.
The two ordinary masses are at least $q/2$ each, proving the bound.

For a nonbad tag, three triple symbols decode to the same state,
so $f=1$ by~\eqref{eq:sums}. In a group containing both paired and
triple symbols at least two incident pairs cross components, so
$f-a/3\ge2-2/3=4/3$. Finally on paired symbols $a=0$, and an
unequal decoded pair cannot close. Indeed the path determines the
second symbol uniquely and the support tag through the first one
already closes it. If the tag is off support, some group contains a
mixed pair or two unequal paired states, proving strictness.
\end{proof}

For bad tags the sum in Lemma~\ref{lem:group} is bounded below by
$-O_k(1)$. Since $\sum_\alpha\xi_\alpha=0$, for large $r$ we get
\begin{align}
 \nabla\Phi(z_*)\cdot\xi-\tfrac12\Tri(z)
 &\le -(q^3-O_k(q^4))(\epsilon-\epsilon_{\rm bad})
       +(O_k(q^3)-q^2/8)\epsilon_{\rm bad}\notag\\
 &\le -q^3\epsilon/2 .\label{eq:first}
\end{align}

\subsection{Second variation}
\begin{lemma}\label{lem:second}
The remainder after the linear term in $\Phi(z)-\Phi(z_*)$ is
\[
 -\tfrac12\left(\Lambda^2+\Big\|\sum_i h_i\Big\|_2^2\right)
       +O_k(q\Lambda^2+q^2W^2).
\]
\end{lemma}
\begin{proof}
The empty graph is constant on the segment. The single edges give
the displayed quadratic by~\eqref{eq:E}. For the other terms insert
the signed measure $\xi$ at two different positions, with the remaining
positions drawn on the segment between $z_*$ and $z$. This computes
the second derivative, summed over ordered choices of positions.
A signed isolate integrates to zero. Every marginal entry on the
segment is $q+O_k(q^2)$.

At rank at least three, start a spanning forest at the two signed
roots, deleting one edge of the path between them if necessary.
Start any unrooted component with a free draw. At least two fresh
constraints remain, giving $O_k(q^2W^2)$ by absolute values.
For two disjoint edges the same estimate holds when the roots are
on different edges. On the same edge their marginal inner product
is $O(\Lambda^2)$ and the other edge costs $O_k(q)$.

For a two-edge path with signed leaves, the pair matrix at the center
has operator norm at most $2q$ by its row and column sums. The bound
is $2q\Lambda^2$. With a signed center and leaf, integrate the free leaf.
The main term $q$ multiplies a signed marginal inner product.
The $O_k(q^2)$ error costs $O_k(q^2W^2)$. This exhausts rank two
since triangles are absent. Taylor's integral formula now gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}, subject to Theorem~\ref{thm:B}]
From~\eqref{eq:tri}, \eqref{eq:first}, Lemma~\ref{lem:second}
and $W^2\le2r\Lambda^2+8\epsilon^2$,
\[
 \rho(z)-\rho(z_*)\le
 -q^3\epsilon/2-(1/2-O_k(q))\Lambda^2+O_k(q^2\epsilon^2).
\]
Since $\epsilon=o(q)$, $q^2\epsilon^2=o(q^3\epsilon)$ whenever
$\epsilon>0$. Thus under these estimates, for large $r$,
\[
 \rho(z_*)-\rho(z)\ge \tfrac14(q^3\epsilon+\Lambda^2).
\]
This local estimate for label laws does not imply stability of
host hypergraphs on its own. Maximality forces $\epsilon=\Lambda=0$, hence
$z=z_*$ by~\eqref{eq:W}. Lemma~\ref{lem:count} gives equal values
and distinct supports, Proposition~\ref{prop:label} gives the palette
classification, and Theorem~\ref{thm:B} gives the degree at $t=r-3$.
\end{proof}

\part{The degree of the maximum}\label{part:degree}
\section{Moments and the critical equation}\label{sec:normal}
In this part $t$ varies independently of the star. We write
$\mathsf P(t,x)=P_{k,t}(x)$, retain $d=k-1$, and put $\omega=2d-1$.
The use of a moment functional lets us reduce large exponents modulo
primes without expanding a polynomial whose degree grows with $k$.

Define the formal linear functional $E_t$ in a variable $D$ by
$E_tD^j=F_j(t)$. It has generating identities
\[
 E_te^{zD}=A(z)^{t/2},\qquad E_t(1+u)^D=(1+2u)^{t/2}.
\]
No positivity is assumed. Applying the second identity to falling
factorials and then using Stirling numbers of the second kind gives
\begin{equation}\label{eq:stir}
 F_j(t)=\sum_{\ell=0}^j\Stir{j}{\ell}
              \prod_{i=0}^{\ell-1}(t-2i).
\end{equation}
These are monic integer polynomials, divisible by $t$ for $j>0$.
Put
\[
 B_j(t,x)=E_t(D+x)^j,\qquad
 C_j(t,x)=t^{-1}E_t[D(D+x)^j].
\]
Both are integral polynomials. Multiplication by $D$ and
differentiation of the exponential generating function give
\[
 B_{j+1}-xB_j=tC_j,\qquad
 C_j(t,x)=\tfrac12\bigl(B_j(t,x)+B_j(t-2,x)\bigr),
\]
since $e^z/A(z)=(1+A(z)^{-1})/2$. From Lemma~\ref{lem:count},
$N=F_{d+1}(t)+3(d+1)xB_d(t,x)$. Substitution in~\eqref{eq:der}
and the first identity yield
\begin{equation}\label{eq:P}
 \mathsf P=B_d(t,x)-C_d(t,0)
         +dx\bigl(B_{d-1}(t,x)-3C_{d-1}(t,x)\bigr).
\end{equation}

\begin{lemma}\label{lem:leading}
The total degree and $x$-degree of $\mathsf P$ are both $d$, with
$[x^d]\mathsf P=-\omega$. Moreover
\begin{align}
 [t^{d-1}]\mathsf P(t,x)&=d(1-x),\label{eq:tlead}\\
 \lim_{t\to\infty}t^{-d}\mathsf P(t,tu)
 &=(1+u)^{d-1}(1-\omega u)-1.\label{eq:slope}
\end{align}
For real $t>1+\|\mathsf P\|_1$, where the norm sums absolute
coefficients in both variables, there is exactly one positive root,
the unique maximizer of $G_{k,t}$ on $[0,\infty)$.
\end{lemma}
\begin{proof}
From $\frac12\log A(z)=z-z^2/2+O(z^3)$,
$F_j(t)=t^j-\binom j2t^{j-1}+O_j(t^{j-2})$ for $j\ge2$.
In particular $F_d-F_{d+1}/t$ starts with $dt^{d-1}$.
The top homogeneous parts of $B_j,C_j$ are both $(t+x)^j$.
Equation~\eqref{eq:P} gives the two formulas. For every $1\le j\le d$
the coefficient of $x^jt^{d-j}$ is
$\binom{d-1}j-\omega\binom{d-1}{j-1}<0$. Each nonzero integer
polynomial in $t$ has its leading sign for $t$ greater than one plus
its coefficient norm, by comparison with the lower powers. Thus
the constant term in $x$ is positive and all others negative.
The assertion follows from~\eqref{eq:der}.
\end{proof}

\section{Generic irreducibility}\label{sec:generic}
Fix a prime $p$ dividing $d$ and write $\nu=p^a\parallel d$,
$m=d/\nu$. We will show that $\nu$ divides the $x$-degree of
every factor. The key is to separate $m$ branches at infinity after
reduction modulo $p$. Each has multiplicity $\nu$. Even if a branch
has a root of smaller inseparable degree, two characteristic-zero
factors cannot share it.

\subsection{A rule for reduction inside moments}
Write $(D)_{\underline j}=D(D-1)\cdots(D-j+1)$. Differentiating the
binomial generating identity $j$ times gives, for every polynomial $f$,
\begin{equation}\label{eq:fall}
 E_t[(D)_{\underline j} f(D)]
 =\prod_{i=0}^{j-1}(t-2i)\, E_{t-2j}f(D+j).
\end{equation}
Indeed the derivatives give the identity on the basis of falling
factorials in $D-j$. For odd $p$, $(D)_{\underline p}\equiv D^p-D$
and the product on the right is $t^p-t$ modulo $p$. One may thus
replace $D^p$ by $D+t^p-t$ inside $E_t$ modulo $p$, even with a
polynomial multiplier. In particular $(D-t)^{p^a}$ may be replaced
by $D-t$. At $p=2$ the corresponding rules are
\[
 D^2\longmapsto D+t^2,\qquad
 D^\nu\longmapsto D+t^2+t^4+\cdots+t^\nu .
\]

By Gauss's lemma take an integer factorization
$\mathsf P=U_1U_2$. The leading $x$-coefficients are constants
prime to $p$, since their product is $1-2d$. By additivity of degrees,
each factor's total degree equals its $x$-degree. We use a variable
$h$ at infinity and a coordinate $y=h(t+x)$, with $t=1/h$ or
$1+1/h$. Multiplying each transformed factor by $h$ to its own degree
gives a polynomial in $h,y$ with leading $y$-coefficient a unit
modulo $p$. Write $\mathsf H_0=h^d\mathsf P(t,x)$ for their product.

In both cases below the reduction of $\mathsf H_0$ is a polynomial
in $Y=y^\nu$, equal to $Y^m-1$ at $h=0$. Over $\olF$ each $m$th root
$\zeta$ of unity has a unique series lift $Y_\zeta(h)$, solving one
coefficient at a time using $m\zeta^{m-1}\ne0$. Over $\olF((h))$
the corresponding factor $y^\nu-Y_\zeta$ has a single geometric
root of multiplicity $\nu$. We say a branch is shared if both
reduced factors vanish at this root. If no branch is shared, both
degrees are multiples of $\nu$.

\subsection{The prime two}
Here $t=1/h$. Formula~\eqref{eq:fall} with $j=1$ gives
$C_j(t,x)=B_j(t-2,x+1)$, so modulo two
$\mathsf P=B_d(t,x)-B_d(t,1)$. Use the rule for $D^\nu$ and put
$V=D+t^2+\cdots+t^{\nu/2}$, with $V=D$ for $\nu=2$.
The equation for the reduction is
\begin{equation}\label{eq:two}
 E_t\left[(Y+h^\nu V)^m-
                (1+h^\nu(V+1))^m\right]=0.
\end{equation}

\begin{lemma}\label{lem:two}
No branch at two is shared.
\end{lemma}
\begin{proof}
For $\zeta\ne1$, the series $Y_\zeta$ is not a square.
Indeed $\deg_t E_tV^j\le j\nu/2$, so below order $\nu$ only the
linear terms in $V$ can modify $Y^m-1$. The factor $h^\nu E_tV$
has only even powers before $h^{\nu-1}$, whose coefficient is one.
Recursion therefore gives no earlier odd power in $Y_\zeta$, and
the coefficient at $\nu-1$ is nonzero because
$\zeta^{m-1}-1\ne0$. Its $\nu$th root has a term with exponent
of denominator $\nu$. No smaller power of two clears that denominator,
so the purely inseparable polynomial $y^\nu-Y_\zeta$ is irreducible.

For $\zeta=1$ the root is exactly $x=1$ modulo two. Sharing would
imply that both $U_i(t,1)$ vanish modulo two, hence
$4\mid\mathsf P(t,1)$ coefficientwise. To exclude this, put
\[
 T_j(t,x)=\sum_{i=0}^j\binom ji x^{j-i}
                 \sum_{\ell=0}^i\Stir i\ell t^\ell,\qquad
 \Delta_j=T_j(t,1)-T_j(t,0).
\]
We claim
\begin{equation}\label{eq:mod4}
 \mathsf P(t,1)/2\equiv \Delta_d+(d/2)\Delta_{d-1}\pmod2 .
\end{equation}
Indeed $B_d(t,1)-C_d(t,0)=B_d(t,1)-B_d(t-2,1)$ is
$2\partial_t T_d(t,1)$ modulo four by~\eqref{eq:stir}.
The generating function $\exp(t(e^z-1)+xz)$ gives
$\partial_t T_d(t,1)=T_d(t,2)-T_d(t,1)$.
Also $C_{d-1}(t,1)\equiv T_{d-1}(t,2)$ modulo two.
These identities in~\eqref{eq:P} give~\eqref{eq:mod4}.

If $4\mid d$ the result is $\Delta_d$. Otherwise it is
$t^2\Delta_{d-2}$, since in characteristic two
\[
 (D+1)^d+D^d+(D+1)^{d-1}+D^{d-1}
 =D(D-1)\bigl((D+1)^{d-2}+D^{d-2}\bigr)
\]
and~\eqref{eq:fall} shifts by two. For $j>0$, $\Delta_j$ is monic
modulo two of degree $j-2^{v_2(j)}$. Indeed the highest surviving
power in $(D+1)^j-D^j$ has this exponent by Frobenius, and each
moment is monic. Since $d>2$ neither case gives zero.
\end{proof}

\subsection{Odd primes and the first possible correction}
Take $t=1+h^{-1}$, so $x=(y-1)/h-1$. Centering the second family
at $t-1$ removes the linear correction. Put
\[
 \mu_j(t)=E_t(D-t)^j,\qquad
 \theta_j(t)=\tfrac12\sum_{\sigma=\pm1}
        E_{t-1+\sigma}(D-(t-1))^j.
\]
We have $\mu_1=\theta_1=0$, $\mu_2=-t$, $\theta_2=2-t$.
Both degrees are at most $\lfloor j/2\rfloor$. For $\mu_j$ this
follows since its exponential generating function has logarithm
$t(\frac12\log A(z)-z)$ starting at order two in $z$. For $\theta_j$
expand after shifting the centered variable by $\sigma$.
By~\eqref{eq:fall} and Frobenius, for every power $p^e$,
\[
 \mu_{ip^e}\equiv\mu_i,\qquad
 \theta_{ip^e}\equiv\theta_i\pmod p .
\]
Indeed the constant shifts $\pm1$ are fixed by Frobenius.

By~\eqref{eq:P}, $\mathsf H_0$ differs by a multiple of $d$ over the
$p$-local integers from
\begin{equation}\label{eq:center}
 \sum_{j=0}^d\binom dj h^j\bigl(\mu_j y^{d-j}-\theta_j\bigr).
\end{equation}
Modulo $p$, only multiples of $\nu$ occur by
$(1+X)^d=(1+X^\nu)^m$. The term $j=\nu$ vanishes and $j=i\nu$
starts at order at least $i\nu-\lfloor i/2\rfloor$. Thus the reduction
in $Y$ has the stated initial form and
\[
 Y_\zeta=\zeta+O(h^{2\nu-1}).
\]

Suppose a branch is shared. Then $Y_\zeta$ has only exponents
divisible by $p$, since otherwise its $\nu$th root has inseparable
degree $\nu$ by the denominator argument at two. In particular the
coefficient at $2\nu-1$ vanishes. The common root has the form
\begin{equation}\label{eq:beta}
 y=\beta+O(h^2),\qquad \beta^\nu=\zeta,\qquad \beta^m=1
\end{equation}
in series in $h^{1/(\nu/p)}$. The last equality follows from
$(\beta^m)^\nu=1$ in characteristic $p$.

Lift the series coefficientwise modulo $p^2$, retaining zeros below
order two and lifting $\beta$ so $\beta^m=1$. For any desired finite
precision take a finite residue extension containing the coefficients,
adjoin a root of a monic lift of its defining polynomial over
$\Z/p^2\Z$, and correct $\beta$ by a multiple of $p$ using the unit
$m\beta^{m-1}$. The resulting ring is free over $\Z/p^2\Z$.
At any such lift both transformed factors vanish modulo $p$, so
$\mathsf H_0$ must vanish modulo $p^2$ to the chosen precision.

If $a=1$, the constant in $h$ is, by~\eqref{eq:slope},
\[
 \beta^d-1-2d(\beta-1)\beta^{d-1}.
\]
Its vanishing modulo $p^2$ forces $\beta=1$ in the residue field,
hence also in the chosen lift. At $y=1$ we have $x=-1$, so the
coefficient of $h$ is $2d$ by~\eqref{eq:tlead}. No shift of order
two changes it. This contradicts vanishing modulo $p^2$.

\subsection{The truncation for higher powers}
For $a\ge2$ write $\ell=\nu/p$. The last term in~\eqref{eq:P} now
drops out modulo $p^2$ after homogenization. Only one term beyond
$y^d-1$ can affect the first decisive coefficient.

\begin{lemma}\label{lem:trunc}
Through order $2\ell$ modulo $p^2$, only $j=0,2\ell$ in
\eqref{eq:center} contribute, for any series $y$ as in~\eqref{eq:beta}.
\end{lemma}
\begin{proof}
The identity $j\binom dj=d\binom{d-1}{j-1}$ gives divisibility by
$p^2$ unless $\ell\mid j$. For $j=i\ell$ with $p\nmid i$ the
coefficient is divisible by $p$, so use the moments of order $i$
modulo $p$. This kills $i=1$ and puts $i\ge3$ above $2\ell$
since $i\ell-\lfloor i/2\rfloor>2\ell$.
For multiples of $\nu$ the ordinary degree bound puts the order
at least $\lceil j/2\rceil$, leaving only $p=3$, $j=\nu=3\ell$.

We prove that $\mu_\nu$ has degree less than $\ell$ modulo nine.
Write
\[
 \tfrac12\log A(z)-z=\sum_{i\ge2}\kappa_i z^i/i!.
\]
The cumulants $\kappa_i$ are integers, since they equal
$[t]\mu_i$ by exponentiation. For $i=3^e$, $e\ge1$, they are
multiples of three since $\mu_{3^e}\equiv\mu_1=0$ modulo three.
A partition with $m_i$ blocks of size $i\ge2$ contributes to the
coefficient of $t^{\sum m_i}$ the product $\prod_i\kappa_i^{m_i}$
times
\[
 M=\frac{\nu!}{\prod_i(i!)^{m_i}m_i!},\qquad
 v_3(M)=\frac{\sum_i m_i(s_3(i)-1)+\sum_i s_3(m_i)-1}{2},
\]
where $s_3$ is the base-three digit sum. The equality follows by
summing $\lfloor n/3^j\rfloor$ over $j\ge1$ to obtain
$v_3(n!)=(n-s_3(n))/2$ and using $s_3(\nu)=1$.

Suppose there are at least $\ell\ge3$ blocks. If no block size is
a power of three, the valuation is at least $3/2$, hence at least
two. Two power-sized blocks supply two factors of three from their
cumulants. With exactly one, the other $\ell-1$ or more blocks give
$v_3(M)\ge1$ and its cumulant supplies the other factor.
This proves the degree assertion. For $\theta_\nu$ expand
$(D-(t-1+\sigma)+\sigma)^\nu$. The term of order $\nu$ uses the
bound just proved at a shifted argument. The intermediate binomial
coefficients vanish modulo nine except possibly at $\ell,2\ell$,
where they contain a factor three and the moments reduce to orders
one and two modulo three. Thus $\deg_t\theta_\nu<\ell$ modulo nine
as well. Multiplication by $h^{3\ell}$ puts both above $2\ell$.
\end{proof}

\paragraph{Why the digit sum matters.}
Take $d=\nu=9$ and $\ell=3$. The ordinary degree bound
$\lfloor9/2\rfloor=4$ puts the $j=9$ term, after $t=1+h^{-1}$,
only at order at least $9-4=5$. This leaves it within reach of
$2\ell=6$. The base-three digit sum and the cumulant factors give
$\deg_t(\mu_9\bmod 9)<3$, and the shift argument gives the same
bound for $\theta_9$. Now the order is at least $9-2=7>6$,
so this term cannot affect either coefficient we need.

\begin{proposition}\label{prop:irred}
The polynomial $\mathsf P$ is irreducible over $\Q(t)$.
\end{proposition}
\begin{proof}
It remains to exclude sharing at odd $p$ with $a\ge2$.
For $i=1,2$,
\[
 \frac1p\binom d{i\ell}=\frac mi\binom{d-1}{i\ell-1}
 \equiv \frac mi(-1)^{i\ell-1}\pmod p ,
\]
by expanding $(1+X^\nu)^m/(1+X)$ through degree $\nu-1$.
These residues are $m,-m/2$. Expanding $y^d$ about $\beta$ shows
that $y^d-1$ has no term below $2\ell$ modulo $p^2$, since its
first possible positive binomial index is $\ell$ and
$y-\beta=O(h^2)$. In the $j=2\ell$ term of Lemma~\ref{lem:trunc}
use $\mu_2=-1-h^{-1}$ and $\theta_2=1-h^{-1}$ modulo $p$.
The coefficient at $2\ell-1$, divided by $p$, is
$(-m/2)(1-\beta^{-2\ell})$. Since $\gcd(2\ell,m)\mid2$, $\beta=\pm1$ in the residue
field, and we use that same sign in the lift.

We need one more coefficient of the root before lifting. Modulo $p$
the term $j=2\nu$ in~\eqref{eq:center} contributes
$-2\binom m2 h^{2\nu}$ through order $2\nu$, since
$\zeta^{m-2}=1$ for $\zeta=\pm1$ and $\zeta^m=1$.
For $m=1$ the term is absent. All higher indices have larger order,
so solving for $Y$ gives
\[
 Y_\zeta=\zeta\bigl(1+(m-1)h^{2\nu}+O(h^{2\nu+1})\bigr),\qquad
 y=\beta\bigl(1+(m-1)h^2+o(h^2)\bigr)
\]
in the residue series, since $m-1$ lies in the prime field.
At order $2\ell$, after division by $p$, the term $y^d-1$ contributes
$m(m-1)^\ell\equiv m(m-1)$ from binomial index $\ell$. The $j=2\ell$ term
contributes $(-m/2)(-2)$, since the shift in $y$ starts at order two.
Their sum is $m^2\ne0$ modulo $p$, contradicting sharing.

Together with Lemma~\ref{lem:two} and the case $a=1$, this assigns
every branch wholly to one factor. Thus each factor degree is divisible
by every exact prime power in $d$, hence by $d$. A factor of $x$-degree
zero is constant by the leading coefficient. This proves irreducibility.
\end{proof}

\section{An effective Runge argument}\label{sec:runge}
Generic irreducibility alone does not exclude infinitely many
reducible specializations. Here one critical point stays bounded
at infinity and the others grow linearly. A product of roots
therefore grows more slowly if it includes the bounded one. We
construct an integer polynomial that tends to zero on all such
slower products in one orbit. If a factor exists at an integer
specialization, a scaled product is an integer, and so is the
polynomial evaluated there. A separate norm estimate excludes zero.

\subsection{Constants and analytic branches}
Let $\|\,\cdot\,\|_1$ be the sum of absolute coefficients and set
\begin{align*}
 \DD(t,x)&=(t+3x)^k,\qquad
 \mathsf Q(h,Y)=-\omega^{d-1}h^d
       \mathsf P\bigl(1/h,Y/(\omega h)\bigr),\\
 \hc&=\max\{2,\|\mathsf P\|_1,\|\mathsf Q\|_1,\|N\|_1,\|\DD\|_1\},
 \qquad \cc=1+\hc,\qquad \hh=(2d-1)!\,(d\hc)^{2d-1}.
\end{align*}
By Lemma~\ref{lem:leading}, $\mathsf Q$ is monic in $Y$ with
integer coefficients. For each subset size $1\le e<d$ define
\begin{align}
 M&=\binom de,\qquad J=e(M-1)^2,\qquad L=J+e(M-1),\qquad U=(J+1)M,\notag\\
 B_0&=\cc^{e(M-1)}(2\hh)^L\hh^{2L},\qquad
 B_1=(U B_0)^{U\,d!},\qquad K=U B_1\cc^{e(M-1)}.\label{eq:bounds}
\end{align}
Our irreducibility threshold is
\begin{equation}\label{eq:tirr}
 \Tirr=2+\max_{1\le e<d}\bigl\{K^M,\ K(2\hh)^{L+1}\bigr\}.
\end{equation}
The maximum takes both expressions for every $e$.

\begin{lemma}\label{lem:branches}
The roots $Y_i(h)$ of $\mathsf Q$ are analytic on a neighborhood of
$|h|\le1/(2\hh)$ and bounded there on the disk by $\cc$.
For $h=1/t$ one of the roots $x_i=Y_i(h)/(\omega h)$ tends to one
and every other $x_i$ grows linearly with nonzero slope.
\end{lemma}
\begin{proof}
For a slope $u$ in~\eqref{eq:slope}, $u\ne-1$ and
$z=1/(1+u)$ satisfies
\begin{equation}\label{eq:z}
 z^d-2dz+\omega=0 .
\end{equation}
A multiple root would satisfy $z^{d-1}=2$ and
$z=\omega/(2d-2)$, impossible for a rational algebraic integer.
Thus $\mathsf Q(0,Y)$ has simple roots, exactly one of them zero.

Let $\Delta(h)=\operatorname{disc}_Y\mathsf Q$ and $\delta=\Delta(0)$.
The Sylvester determinant for $\mathsf Q,\mathsf Q_Y$ gives
$\|\Delta\|_1\le\hh$. On the disk,
$|\Delta(h)-\delta|\le\hh|h|\le1/2$ and $\delta$ is a nonzero
integer. Local implicit roots therefore continue on a slightly
larger simply connected disk without collisions. The usual monic
root bound gives $|Y_i|\le1+\hc$ on the stated disk. The zero-slope
branch has $Y_i=O(h)$ and bounded $x_i$, whose limit is one
by~\eqref{eq:tlead}.
\end{proof}

\begin{lemma}[Clearing Taylor denominators]\label{lem:clear}
All Taylor coefficients lie in the splitting field $E_0$ of
$\mathsf Q(0,Y)$ over $\Q$, of degree at most $d!$. For $j\ge1$,
$\delta^{2j-1}[h^j]Y_i$ is an algebraic integer. In any product of
these series, allowing repetitions, $\delta^{2L}$ clears denominators
through order $L$.
\end{lemma}
\begin{proof}
Let $\alpha=Y_i(0)$. The integer $\delta$ is, up to sign, the product
of $\mathsf Q_Y(0,\alpha)$ over the initial roots. Each is integral,
so $\delta/\mathsf Q_Y(0,\alpha)$ is integral. Expand $\mathsf Q$
at $(0,\alpha)$ and solve recursively for the coefficient of order
$j$ by dividing by this derivative. All operations stay in $E_0$.
Apart from the unknown linear term, $v\ge1$ positive-order coefficients
with indices summing to $j-f$ require by induction denominator exponent
at most $2(j-f)-v$. Here $f\ge1$ or $v\ge2$, leaving room for one
more power of $\delta$. Terms with $v=0$ were integral. The product
assertion follows by adding exponents.
\end{proof}

\subsection{An integer auxiliary on a whole orbit}
Fix a subset $S$ of $e$ branches containing the bounded one, and write
\[
 W_S=\prod_{i\in S}\omega x_i,\qquad
 D_S=[\Q(t,W_S):\Q(t)]\le M .
\]
Its distinct conjugates over $\Q(t)$ are products of the same size,
of growth $t^{e-1}$ or $t^e$. Two subsets may give the same product.
We count that conjugate just once, both in $D_S$ and in the linear
system below. Both rates occur. Indeed by
Proposition~\ref{prop:irred} the Galois group of the splitting field
over $\Q(t)$ acts transitively on the roots. Send a root outside $S$
to the bounded root. The image of $S$ omits that root. Let $s$ be
the number of slower conjugates, so $1\le s<D_S$.

A second action will give rational coefficients. The automorphisms
of $E_0/\Q$ act coefficientwise on Laurent series in $h$, fixing
$t=1/h$. They permute all the roots of the minimal polynomial of
$W_S$ and preserve their orders at infinity. In particular they
permute the slower conjugates among themselves. We do not need this
second action to be transitive.

\begin{lemma}\label{lem:aux}
There is a nonzero integer polynomial
\[
 R(t,w)=\sum_{a=0}^J\sum_{j=0}^{D_S-1}r_{aj}t^a w^j,\qquad
 |r_{aj}|\le B_1,
\]
such that for every slower conjugate $W'$ the Laurent expansion of
$R(t,W')$ has no nonnegative powers of $t$.
\end{lemma}
\begin{proof}
For each slower conjugate set the coefficients at powers
$0,\ldots,J+e(D_S-1)$ equal to zero. This includes all possible
nonnegative powers. The excess of unknowns over equations satisfies
\[
 D_S(J+1)-s(J+e(D_S-1)+1)
 \ge J+1-e(D_S-1)^2\ge1 .
\]
The row space is stable under coefficient automorphisms. Its unique
reduced row echelon form is therefore rational.

Scale the system by $\delta^{2L}$. Each entry before scaling is a
Taylor coefficient of order at most $L$ in a product of at most
$e(M-1)$ of the $Y_i$, since $h^eW'$ is a product of $e$ such series.
By Lemma~\ref{lem:clear} the new entries are integral. Cauchy's
estimate on $|h|=1/(2\hh)$ and $|\delta|\le\hh$ bound every
conjugate of each entry by $B_0$.

Choose independent rows and pivot columns giving a nonsingular
minor $\mathfrak m$ of full rank. Set one free coordinate to one
and the others to zero. The solution is rational by the row-space
argument, with entries $\mathfrak m'/\mathfrak m$ by Cramer's rule.
Every conjugate of either minor is bounded by $(UB_0)^U$ by expansion
of the determinant. Multiply by $\operatorname{Norm}_{E_0/\Q}
(\mathfrak m)$. Each coordinate is now a rational algebraic integer,
being $\mathfrak m'$ times the remaining factors in the norm. Its
absolute value is at most $(UB_0)^{U d!}=B_1$. For rank zero take
a coordinate vector.
\end{proof}

\subsection{Smallness and nonvanishing}
\begin{proposition}\label{prop:runge}
For each integer $t\ge\Tirr$, the polynomial $\mathsf P(t,x)$
is irreducible over $\Q$.
\end{proposition}
\begin{proof}
For slower $W'$ the function $h^L R(1/h,W')$ is analytic on the
disk of Lemma~\ref{lem:branches} and vanishes to order at least
$L+1$ at zero. On the boundary it is bounded by $K$, using
$|h^eW'|\le\cc^e$ and $a+ej\le L$. Divide by $h^{L+1}$ and apply
the maximum principle to get
\begin{equation}\label{eq:small}
 |R(t,W')|\le K(2\hh)^{L+1}/t\qquad (t\ge2\hh).
\end{equation}

For nonvanishing take the product $\mathcal R(t)$ of $R(t,W')$
over \emph{all} $D_S$ conjugates. It is nonzero because
$\deg_w R<D_S$. Each $\omega x_i$ satisfies the monic polynomial
$-\omega^{d-1}\mathsf P(t,Y/\omega)$ over $\Z[t]$.
Thus $\mathcal R$ is integral over $\Z[t]$ and belongs to $\Q(t)$,
so lies in the integrally closed ring $\Z[t]$.
On $|t|=1$ all the scaled roots are bounded by $\cc$ by the monic
bound, since the monic polynomial is $t^d\mathsf Q(1/t,Y/t)$.
Consequently $|\mathcal R(t)|\le K^M$ there, first away from branch
points by continuation and then everywhere by continuity.
Cauchy's estimate bounds each coefficient by $K^M$. The leading
coefficient is a nonzero integer, so no zero has modulus larger
than $1+K^M$.

At a reducible integer specialization choose a proper rational factor
containing the bounded branch. The roots are distinct on the disk,
so they select a subset $S$ as above. The corresponding product
$W_S(t)$ is rational by the factor coefficients and integral by the
monic equation, hence an integer. For $t\ge\Tirr$ the integer
$R(t,W_S(t))$ is nonzero by the product bound and has modulus
less than one by~\eqref{eq:small}. This is impossible.
\end{proof}

\paragraph{A small example.}
For $k=4$, $\omega=5$. For the one-element subset the auxiliary
$w-5$ works. For the two-element subsets containing the bounded
branch one may use
\[
 \begin{split}
 R_2(t,w)={}&1875+15000t-13875t^2+3375t^3\\
 &+(-70-630t+405t^2)w+(-1+9t)w^2.
 \end{split}
\]
If $s(h)$ is the zero-slope root of $\mathsf Q$, the cancellation
test reduces $h^7R_2(1/h,sY/h^2)$ modulo $h^8$ and the remaining
quadratic $\mathsf Q/(Y-s)$. Both remainder coefficients vanish.
The two orbit products are $-25$ and
\[
 -83574453125+267170156250t-189943125000t^2+41539921875t^3 .
\]
The companion computes these examples independently of the general
bounds.

\section{The degree of the value}\label{sec:value}
An algebraic number can lose degree under a rational function.
For example, $\sqrt[4]{2}$ has degree four and its square has degree two.
It suffices here to distinguish the bounded critical branch from
all the others as functions. Transitivity then separates every pair,
and a determinant detects the specializations where separation could fail.

\begin{lemma}[An integral obstruction]\label{lem:norm}
If $d\ge3$ and $w$ is an algebraic integer satisfying
$(1-2w)^d=1-dw$, then $w=0$.
\end{lemma}
\begin{proof}
Write $d=2^a m$ with $m$ odd. In the ring of algebraic integers,
$(1-2w)^m$ is one modulo two. Squaring a number congruent to one
modulo $2^j$ for $j\ge1$ makes it one modulo $2^{j+1}$. Hence
$dw$ is divisible by $2^{a+1}$, so $mw$ and then $w$ are divisible
by two. If $w\ne0$, the nonzero integer norm of $w/2$ gives an
embedding where $x=|w|\ge2$. But
\[
 |1-2w|^d\ge(2x-1)^d>1+dx\ge|1-dw|
\]
there. The strict inequality follows at $d=3$ by expansion, and
multiplication by $2x-1$ proves the next case.
\end{proof}

The bounded branch has critical value tending to one. For slope
$u\ne0$, take $z=1/(1+u)$ as in~\eqref{eq:z}. The limit is
\begin{equation}\label{eq:limit}
 \frac{1+3(d+1)u(1+u)^d}{(1+3u)^{d+1}}
       =\frac{d+1-dz}{(3-2z)^d}.
\end{equation}
Indeed the numerator after clearing powers of $z$ is
$z^{d+1}+3(d+1)(1-z)=(3-2z)(d+1-dz)$ by~\eqref{eq:z}.
There is no pole since the algebraic integer $z$ cannot be $3/2$.
Equality to one would give Lemma~\ref{lem:norm} with $w=z-1\ne0$.
Thus the bounded value differs from all others. If two value functions
agreed, a field automorphism over $\Q(t)$ sending the first critical
point to the bounded one would contradict this distinction.
All $d$ critical values are therefore distinct over the function field.

\subsection{An integer determinant}
Put $m_0=k(d-1)$. For $0\le i<d$ start a row with
$V=N^i\DD^{d-1-i}$. For $j=m_0,m_0-1,\ldots,d$ replace
\begin{equation}\label{eq:reduction}
 V\ \longleftarrow\ \omega V+([x^j]V)x^{j-d}\mathsf P .
\end{equation}
Always perform the step, even when the coefficient vanishes. It
cancels $x^j$ and multiplies the residue class by $\omega$.
Let $J_k(t)$ be the determinant of the resulting rows in increasing
powers $1,x,\ldots,x^{d-1}$ and increasing order of $i$.

\begin{lemma}\label{lem:det}
$J_k$ is a nonzero integer polynomial of degree at most $dm_0$ and
\[
 \|J_k\|_1\le V_0:=d!\left(\hc^{d-1}(2\hc)^{m_0-d+1}\right)^d.
\]
If $\mathsf P(t,x)$ is irreducible at an integer $t$ and $J_k(t)\ne0$,
then for any root $\alpha$ its value $G_{k,t}(\alpha)$ generates
$\Q(\alpha)$.
\end{lemma}
\begin{proof}
Evaluate every reduced row at the generic critical points. The result
is a Vandermonde matrix in the distinct values with column factors
$\omega^{m_0-d+1}\DD(t,x_i)^{d-1}$, all nonzero. Thus the rows
were independent. The initial total degree is at most $m_0$ and
\eqref{eq:reduction} preserves this bound. Each step multiplies
coefficient norm by at most $\omega+\|\mathsf P\|_1\le2\hc$.
Expanding the determinant proves both estimates.

At the specialization the linear factor $t+3x$ cannot vanish at a
root of the irreducible polynomial of degree $d>1$. Nonvanishing
of $J_k(t)$ gives $d$ independent residues in $\Q[x]/(\mathsf P)$.
Dividing by the common nonzero factor gives independence of
$1,G,\ldots,G^{d-1}$ evaluated at $\alpha$. Thus the value has
degree $d$ inside the degree-$d$ field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
With~\eqref{eq:bounds}, \eqref{eq:tirr} and Lemma~\ref{lem:det}, set
\begin{equation}\label{eq:threshold}
 \boxed{\displaystyle T(k)=2+\max\{\Tirr,V_0,\hc\}.}
\end{equation}
Propositions~\ref{prop:irred} and~\ref{prop:runge} give the two
irreducibility statements. For $t\ge T(k)$, Lemma~\ref{lem:leading}
gives the maximum. The integer leading coefficient and the norm bound
exclude a zero of $J_k$ there, so Lemma~\ref{lem:det} proves the
field equality.
\end{proof}

All inputs to~\eqref{eq:threshold} are integer coefficient norms or
functions of $k$. Rounding up to powers of two gives, for example,
$T(7)\le2^{428008676004781}$. This bounds the arithmetic threshold only.

\section{Arithmetic at every even parameter}\label{sec:small}
Throughout this section $t\ge2$ is even and $k\ge4$. We first locate
the maximum for all $k$. To prove Theorem~\ref{thm:C} we must then
show both that the critical point has degree $d$ and that its value
retains that degree. The arguments here do not use the determinant
of Section~\ref{sec:value}.

\subsection{The positive critical point}
\begin{proposition}\label{prop:positive}
For every $k\ge4$ and even $t\ge2$, the only positive critical point
of $G_{k,t}$ lies in $(0,1)$ and uniquely maximizes it on $[0,\infty)$.
\end{proposition}
\begin{proof}
Write $F_n=F_n(t)$. A successful transformed word on the $t/2$
pairs extends in one way on each used pair and two ways on each
unused pair (Lemma~\ref{lem:count}). Thus $F_1=tF_0=t$ and
$(t/2)F_n\le F_{n+1}<tF_n$ for $n\ge1$. Set
$f_j=[x^j]\mathsf P(t,x)/\binom dj$. By~\eqref{eq:P},
$f_0=F_d-F_{d+1}/t>0$ and, for $1\le j\le d$ and $n=d-j$,
\[
 f_j=(j+1)F_n-3jF_{n+1}/t\le (1-j/2)F_n .
\]
Since $f_d=1-2d<0$, there is one sign change whatever the linear
term. Descartes' rule and~\eqref{eq:der} give a unique positive
root and the asserted maximum. Finally $C_j(t,x)=B_j(t-2,x+1)$
in~\eqref{eq:P} gives
\[
 \mathsf P(t,1)=d![z^d]A(z)^{t/2-1}e^z\bigl((2-z)e^z-2-z\bigr)<0 .
\]
The bracket vanishes through degree two and has coefficient
$(2-m)/m!$ for $m\ge3$. The other factor has positive coefficients.
\end{proof}

For $k=5,6$ we also have $x_*>1/2$. Indeed the values of
$2^d\mathsf P(t,1/2)$ at $t=2$ are $33,43$, respectively.
For $t=4+v$ the same expressions, by~\eqref{eq:stir} and~\eqref{eq:P},
are
\[
 \begin{array}{ll}
 k=5:&577+576v+216v^2+32v^3,\\
 k=6:&2863+3890v+2040v^2+560v^3+80v^4 .
 \end{array}
\]
This lower bound fails already at $k=8$, $t=2$, where
$P_{8,2}(1/2)=-865/128$.

\subsection{Irreducibility in degrees four and five}\label{sec:translate}
For $k=5$ expansion gives
\begin{align*}
 P_{5,t}(1+y)={}&2-4t+2(10-18t+6t^2-2t^3)y\\
 &+2(-21+15t-9t^2)y^2+2(4-10t)y^3-7y^4 .
\end{align*}
Thus Eisenstein at two applies for every integer $t$, since
$2-4t\equiv2\pmod4$.

For $k=6$ write $P_{6,t}(y-1)=\sum_{j=0}^5 c_j y^j$.
The leading coefficient is $-9$ and each lower coefficient is
divisible by five in $\Z[t]$. Direct translation gives
\[
\begin{array}{c|rrrrr}
 t\bmod5&0&1&2&3&4\\ \hline
 c_0/5\bmod5&2&0&1&1&4\\
 c_1/5\bmod5&4&4&4&3&1
\end{array}
\]
so Eisenstein at five applies unless $t\equiv1\pmod5$. In the remaining
class $25\nmid c_1$. In an integer factorization into two positive
degrees, obtained by Gauss's lemma, both leading coefficients survive
modulo five. Both reductions must be monomials since their product
is $y^5$ modulo five. If both degrees were at least two, both constant
and linear coefficients of both factors would be multiples of five,
forcing $25\mid c_1$. Hence a linear factor is necessary. But at even
$t$ the original polynomial reduces modulo two to $x^5+x+1$,
which has no root. Its leading coefficient is odd, so a linear
factor would survive. This proves irreducibility.

\subsection{Prime degrees and the quartic value}\label{sec:primevalue}
Whenever $\mathsf P(t,x)$ is irreducible, the value
$\rho=G_{k,t}(x_*)$ is irrational. Indeed $x_*$ is a multiple root of
\[
 N(t,x)-\rho(t+3x)^k
\]
by stationarity. This polynomial is nonzero since $G_{k,t}$ is
nonconstant. If $\rho$ were rational, conjugation would force
$\mathsf P(t,x)^2$ to divide it, impossible since $2d>k$.
Whenever $d$ is prime, the tower law now gives $\Q(\rho)=\Q(x_*)$.
This settles $k=6$ and will also apply at $k=12$.

\paragraph{Moving the pole to infinity.}
For the even-degree arguments, put
\[
 z=\frac{x-1}{t+3x},\qquad x=\frac{1+tz}{1-3z},\qquad
 H(z)=G_{k,t}\left(\frac{1+tz}{1-3z}\right).
\]
Since $t+3x=(t+3)/(1-3z)$, $H$ is a polynomial of degree at most $k$.
By~\eqref{eq:der},
\begin{equation}\label{eq:mobius}
 H'(z)=\frac{3kt}{(t+3)^k}C(z),\qquad
 C(z)=(1-3z)^d\mathsf P\left(t,\frac{1+tz}{1-3z}\right).
\end{equation}
Here $C$ denotes the transformed polynomial, distinct from the
moments $C_j$. When $\mathsf P$ is irreducible its roots avoid
$-t/3$, and $C(1/3)=(1-2d)(1+t/3)^d\ne0$. The change of variable
therefore identifies the two sets of $d$ conjugate roots.

\paragraph{Excluding a quadratic value for $k=5$.}
Readers who accept the $2$-adic separation in Proposition~\ref{prop:power}
may skip this argument, which we include for those who prefer an
elementary proof without local fields.
Write $C(z)=\sum_{j=0}^4 c_jz^j$. If
$P_{5,t}(1+y)=\sum_j b_j y^j$, then
$C(z)=\sum_j b_j(t+3)^j z^j(1-3z)^{4-j}$. For even $t$ the
translation in Section~\ref{sec:translate} gives
$(b_0,b_1,b_3)\equiv(2,4,0)\pmod8$, $b_2\equiv2\pmod4$ and $b_4$
odd. Hence
\[
 c_1\equiv4,\quad c_3\equiv0\pmod8,\qquad
 c_2\equiv0,\quad c_4\equiv1\pmod2 .
\]
In particular $H$ is quintic. If $[\Q(\rho):\Q]=2$, its two
conjugates $a,b$ each occur at two of the four simple critical
points, since each embedding of $\Q(\rho)$ extends twice.
Each occurrence gives at least a double zero, so for some quadratic
polynomial $U$,
\[
 (H-a)(H-b)=U(H')^2 .
\]
Translate the variable to remove
the fourth power and scale $H,a,b$ together to make $H$ monic.
Write the resulting polynomial as $H=z^5+Bz^3+Dz^2+Ez+F$.
Comparing degrees ten and nine gives $U=(z^2+v)/25$ for some
constant $v$. At degree seven we get $2D=4D/5$, hence $D=0$.

The translated derivative would thus have zero linear coefficient.
The translation in $C$ is by $-c_3/(4c_4)$, so this requires
\[
 0=8c_4^2 C'\left(-\frac{c_3}{4c_4}\right)
   =8c_4^2c_1-4c_4c_3c_2+c_3^3\equiv32\pmod{64},
\]
a contradiction. Having excluded degrees one and two, we obtain
$\Q(\rho)=\Q(x_*)$ also in degree four.

\subsection{An odd-degree criterion}\label{sec:oddcriterion}
For even $t$ and $n\ge1$, $F_n(t)/t$ is odd. In~\eqref{eq:stir}
the term $\ell=1$ contributes one after division and every higher
term is even. In particular $F_n(t)$ is even.

\begin{proposition}\label{prop:odd}
Let $d\ge3$ be odd. Suppose that
\[
 f(X)=1+X(X+1)^{d-1}\ \text{is irreducible over }\mathbb F_2,
 \qquad \gcd(d+1,2^d-1)=1 .
\]
Then for every even $t\ge2$ the critical polynomial is irreducible
over $\Q$ and $\Q(G_{k,t}(x_*))=\Q(x_*)$.
\end{proposition}
\begin{proof}
Modulo two, $B_j(t,x)\equiv x^j$ and $C_j(t,x)\equiv(1+x)^j$.
Since $d$ is odd, \eqref{eq:P} gives $\mathsf P(t,x)\equiv f(x)$.
The leading coefficient is odd, so irreducibility lifts to $\Q$.

Let $\alpha=x_*$, $\rho=G_{k,t}(\alpha)$ and
$R=\Z_{(2)}[\alpha]$, where $\Z_{(2)}$ consists of rationals with
odd denominator. Dividing $\mathsf P$ by its leading coefficient
makes it monic over $\Z_{(2)}$. Thus $R$ is free of rank $d$ and
$R/2R=\mathbb F_{2^d}$, generated by the root $\bar\alpha$ of $f$.
As $f(0)=1$, $t+3\alpha$ has nonzero residue. Its multiplication
matrix is invertible modulo two, hence has unit determinant over
$\Z_{(2)}$. Thus $t+3\alpha$ is a unit of $R$.

Stationarity gives $\rho=N_x(t,\alpha)/(3k(t+3\alpha)^d)$.
To obtain a nonconstant residue, write
\[
 \rho=\frac{B_d(t,\alpha)+d\alpha B_{d-1}(t,\alpha)}{(t+3\alpha)^d},
 \qquad
 V=\frac{\rho-(d+1)/3^d}{t}.
\]
On a common denominator the subtraction cancels the leading
power of $\alpha$ and leaves a numerator divisible by $t$ over
$\Z_{(2)}$. Thus $V\in R$. After division by $t$ the correction
from $(d+1)((t+3\alpha)^d-(3\alpha)^d)/3^d$ vanishes modulo two
because $d+1$ is even. Since each $F_n/t$ for $n>0$ is odd,
$(B_j(t,x)-x^j)/t\equiv(1+x)^j+x^j\pmod2$. Consequently
\begin{align*}
 \bar\alpha^d\bar V
 &=(1+\bar\alpha)^d+\bar\alpha^d+
 \bar\alpha\bigl((1+\bar\alpha)^{d-1}+\bar\alpha^{d-1}\bigr)\\
 &=(1+\bar\alpha)^{d-1}=\bar\alpha^{-1}
\end{align*}
by $f(\bar\alpha)=0$. Thus $\bar V=\bar\alpha^{-(d+1)}$. The gcd condition makes this power map
invertible on $\mathbb F_{2^d}^{\times}$, so $\bar\alpha$ is a
power of $\bar V$. A rational relation of degree less than $d$ for
$V$ could be scaled to integral coefficients with at least one odd
coefficient and reduced modulo two, contradicting the degree of
$\bar V$. Thus $\Q(\rho)=\Q(V)=\Q(\alpha)$.
\end{proof}

For $d=3,7,9,15$, the coefficient masks of $f$, with bit $i$ storing
$[X^i]f$, are respectively
$\mathtt{0xB},\mathtt{0xAB},\mathtt{0x203},\mathtt{0xAAAB}$.
In each case $\gcd(d+1,2^d-1)=1$ and
\[
 \gcd(f,X^{2^i}-X)=1\qquad(1\le i\le\lfloor d/2\rfloor).
\]
These checks take at most seven squarings of $X$ modulo $f$,
taking a gcd after each. They exclude every possible factor of
degree at most $d/2$, since an irreducible factor of degree $i$
divides $X^{2^i}-X$. This proves the claim for $k=4,8,10,16$,
including the composite degrees nine and fifteen.

\subsection{Power-of-two degrees}\label{sec:power}
Let $d=2^a$ with $a\ge2$. We will distinguish every two critical
values by integrating the transformed derivative between their
critical points. First we determine the possible $2$-adic distances
between the endpoints.

\paragraph{Two Eisenstein polynomials.}
For every integer $t$, Section~\ref{sec:generic} gives
$\mathsf P(t,x)\equiv B_d(t,x)-B_d(t,1)\equiv(x+1)^d\pmod2$
by Frobenius. Since $4\mid d$, \eqref{eq:mod4} gives
$\mathsf P(t,1)/2\equiv\Delta_d\equiv1\pmod2$ from
$(D+1)^d-D^d\equiv1$. Thus $\mathsf P(t,1+y)$ is Eisenstein at two.

Return to even $t$ and write the polynomial in~\eqref{eq:mobius} as
$C(z)=\sum_{j=0}^d\binom dj u_jz^j$. In the notation of
Proposition~\ref{prop:positive}, $f_0,f_d$ are odd and
$f_j\equiv j\pmod2$ for $0<j<d$ by the parity of $F_n/t$.
Expanding $(1+tz)^i(1-3z)^{d-i}$ in the term indexed by $i=\ell+n$
gives
\[
 u_j=\sum_{\ell=0}^j\sum_{n=0}^{d-j}
 \binom j\ell\binom{d-j}n t^\ell(-3)^{j-\ell} f_{\ell+n}.
\]
Only $\ell=0$ survives modulo two. Thus $u_d$ is odd and, for
$0<j<d$, $u_j\equiv1+(d-j)2^{d-j-1}\pmod2$.
The only even $u_j$ are $u_{d-1}$ and $u_0=\mathsf P(t,1)\equiv2\pmod4$.
All intermediate binomial coefficients are even, so $C$ too is
Eisenstein at two.

\begin{lemma}\label{lem:distances}
Let $v$ be the valuation on $\overline{\Q}_2$ normalized by $v(2)=1$.
For distinct roots $\alpha,\beta$ of $C$ we have
\[
 v(\alpha)=v(\beta)=1/d,\qquad v(\beta-\alpha)=1/Q,\qquad
 Q=2^m,\quad 0\le m\le a-1 .
\]
\end{lemma}
\begin{proof}
The first assertion follows from Eisenstein, by comparing the
constant and leading terms. Set $\delta=\beta-\alpha$ and expand
\[
 C(\alpha+s)=\sum_{j=1}^d\binom dj w_j s^j,\qquad
 w_j=\sum_{n=j}^d\binom{d-j}{n-j}u_n\alpha^{n-j}.
\]
Then $v(w_j)\ge0$, with equality at every power of two since $u_j$
is odd there. Also $v_2\binom dj=a-v_2(j)$ since row $d-1$ of
Pascal's triangle is odd. At $s=\delta$ the least valuation must
occur at least twice. Since $v(\delta)>0$, each non-power $j$ has
larger valuation than the term at $2^{v_2(j)}$. At $j=2^i$ the
valuations are $a-i+2^i v(\delta)$. Their successive differences
$2^i v(\delta)-1$ strictly increase, so one vanishes, as claimed.
\end{proof}

\begin{proposition}\label{prop:power}
For every $d=2^a\ge4$ and every even $t\ge2$, the $d$ conjugate
critical points of $G_{k,t}$ have pairwise distinct values.
\end{proposition}
\begin{proof}
Use $\alpha,\beta,\delta,Q,m$ as in Lemma~\ref{lem:distances}
and its proof. By~\eqref{eq:mobius} it suffices to prove
$\int_\alpha^\beta C(z)\,dz\ne0$. Integrals here mean differences
of polynomial antiderivatives in characteristic zero.

\paragraph{Isolating the two possible leading terms.}
The parity of the $u_j$ gives, for odd $c=u_0-1$ and integers $r_j$,
\[
 C(z)=(1+z)^d+c+dz^{d-1}+2S(z),\qquad
 S(z)=\sum_{j=1}^d\binom dj r_jz^j .
\]
The expression $C-(1+z)C'/d$ cancels the full binomial power.
Integration by parts, using $C(\alpha)=C(\beta)=0$, gives
\begin{align}
 \frac{d+1}{d}\int_\alpha^\beta C(z)\,dz
 &=\int_\alpha^\beta \left(C(z)-\frac{1+z}{d}C'(z)\right)\,dz\notag\\
 &=c\delta+A_0-(\beta^{d-1}-\alpha^{d-1})
             +2\int_\alpha^\beta R(z)\,dz,\label{eq:integral}
\end{align}
where $A_0=(\beta^d-\alpha^d)/d$ and
$R=S-(1+z)S'/d\in\Z[z]$ since $j\binom dj/d=\binom{d-1}{j-1}$.

Factoring out $\delta$ gives
$v(\beta^{d-1}-\alpha^{d-1})\ge1/Q+1-2/d>1/Q=v(c\delta)$.
The coefficients of $R(\alpha+s)$ have nonnegative valuation.
Termwise integration therefore bounds the valuation of the last
term in~\eqref{eq:integral} below by
\[
 1+\min_{i\ge1}\bigl(i/Q-v_2(i)\bigr)=2-m .
\]
Indeed only powers of two compete, and the minimum occurs at
$Q$ and $2Q$.

In $A_0$ the term $\binom di\alpha^{d-i}\delta^i/d$ has valuation
\[
 1-i/d+i/Q-v_2(i)\qquad (1\le i\le d).
\]
Again only powers of two compete because $1/Q-1/d>0$. From $i$
to $2i$ the difference is $i(1/Q-1/d)-1$. This is negative through
$i=Q$ and positive thereafter whenever another power is available.
Thus the minimum is unique, at $i=2Q$, and
\[
 v(A_0)=2-m-2Q/d<2-m .
\]
It remains to compare this with $1/Q$. For $m=0$ it is larger,
and for $m\ge2$ it is smaller. For $m=1$ equality holds only if
$1-4/d=1/2$, that is, $d=8$. Outside this tie the unique least
term proves nonvanishing.

\paragraph{The tie at $d=8$, $Q=2$.}
Write $O_v(b)$ for a quantity of valuation at least $b$.
Here $v(\delta)=1/2$ and $v(\alpha)=1/8$.
In $C(\alpha)=0$ the intermediate terms have valuation at least
$3/2$. Since $u_8$ is odd and $u_0\equiv2\pmod4$,
\[
 \alpha^8=2+O_v(3/2).
\]
In the formula for $w_2$ the coefficients of $\alpha,\alpha^2,\alpha^3$
are $6u_3,15u_4,20u_5$, respectively. For $w_4$ the corresponding
binomial coefficients are $4,6,4$. Consequently
\[
 w_2=1+\alpha^2+O_v(1/2),\qquad w_4=1+O_v(1/2).
\]
In $C(\alpha+\delta)=0$ only $j=2,4$ contribute below valuation
$7/2$, by the bounds in Lemma~\ref{lem:distances}. Dividing by
$70w_4\delta^2$, of valuation two, gives
\[
 \delta^2=-\frac{28w_2}{70w_4}+O_v(3/2)
          =2(1+\alpha^2)+O_v(3/2).
\]
In particular $\delta^4/4=1+O_v(1/2)$. The only term of $A_0$
below valuation $3/4$ is the one at $i=4$, so
\[
 A_0=(70/8)\alpha^4\delta^4+O_v(3/4)=\alpha^4+O_v(3/4).
\]
If the integral vanished, \eqref{eq:integral} and the oddness of
$c$ would imply $\delta=\alpha^4+O_v(3/4)$. Squaring gives
$\delta^2=\alpha^8+O_v(3/2)=2+O_v(3/2)$, contradicting the term
$2\alpha^2$ of valuation $5/4$. This proves separation in the last
case as well.
\end{proof}

\newpage
\subsection{Factor tests and value recovery from two roots}\label{sec:factors}
Write $P(x)=\mathsf P(t,x)=P_{k,t}(x)$. For $k=12$ a translation
and the prime-degree argument suffice. For $k=11,7$ we first restrict
the possible factor degrees. Whenever $P$ is irreducible we can then
recover the value field by separating two critical points.

\begin{lemma}\label{lem:factors}
For $d\in\{10,11\}$ the polynomial $P$ is irreducible over $\Q$.
For $d=6$ it is reducible if and only if $t\equiv2\pmod3$ and
$P$ has a rational root.
\end{lemma}
\begin{proof}
By Gauss's lemma we may work with integer factorizations.
At a prime $p\nmid 1-2d$ every factor retains its degree modulo $p$.
Let $h\in\Z[x]$ be a monic lift of a monic irreducible factor of
$P\bmod p$. If two factors of $P$ reduce to multiples of $h$, both
belong to $(p,h)$, so their product lies in $(p^2,h)$. Thus a
nonzero remainder of $P$ modulo $(h,p^2)$ forces all copies of
$h\bmod p$ into a single factor.

The congruences below follow by expanding~\eqref{eq:stir} and~\eqref{eq:P}.
Since $P$ has coefficients in $\Z[t]$, it suffices to check $t$ modulo
$p^2$, even when the answer depends only on $t\bmod p$.

\paragraph{Degree eleven.}
Modulo eleven, $P(x)\equiv(x+1)^{11}$. The constant term after
translation satisfies
\[
 \begin{array}{c|*{11}{r}}
 t\bmod 11 &0&1&2&3&4&5&6&7&8&9&10\\ \hline
 P(-1)/11\bmod 11 &5&7&1&3&3&3&4&7&1&1&7
 \end{array}
\]
Thus $P(y-1)$ is Eisenstein at eleven.

\paragraph{Degree ten.}
Modulo five, $P$ is the product of the fifth powers of the factors
in the middle column. The remainders appear in the same order.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$t\bmod5$ & $h$ & $P\bmod(h,25)$\\
\midrule
0 & $x^2+2$ & $15+10x$\\
1 & $x^2+2x-1$ & $20+5x$\\
2 & $x^2-x+1$ & $15+10x$\\
3 & $x+2,\ x-1$ & $10,\ 15$\\
4 & $x,\ x-2$ & $20,\ 5$\\
\bottomrule
\end{tabular}
\end{center}
The quadratics have nonsquare discriminant modulo five. The factor
test therefore leaves only a possible split into two quintics. But
\[
 P(x)\equiv(x+1)^2 h(x)^2\pmod2,\qquad h(x)=x^4+x^3+x^2+x+1.
\]
The quartic has no root modulo two and is not divisible by $x^2+x+1$,
so it is irreducible. The remainder of $P$ modulo $(h,4)$ is $2x^3$
for $t\equiv0\pmod4$ and $2x^2$ for $t\equiv2\pmod4$. One factor
must therefore have degree at least eight, excluding the split.

\paragraph{Degree six.}
For $t\equiv0\pmod3$ we have $P(x)\equiv x^6\pmod3$ and
$P(0)\equiv6\pmod9$. For $t\equiv1\pmod3$ we have $P\equiv h^3\pmod3$
with $h=x^2-x-1$ irreducible modulo three and remainder $6+3x$
modulo $(h,9)$. The test gives irreducibility in both classes.
For $t\equiv2\pmod3$ we have $P(1+y)\equiv y^6\pmod3$ and
$P'(1)\equiv3\pmod9$. In a split into two factors of degrees at
least two, both would reduce to monomials, so their constant and
linear coefficients would all be divisible by three. This would
force $9\mid P'(1)$. Hence any split requires a linear factor.
\end{proof}

\newpage
\begin{proposition}[Value recovery from two roots]\label{prop:tworoots}
Let $d\ge6$ satisfy $d\equiv2\pmod4$ and let $t\ge2$ be even.
If $P_{k,t}$ is irreducible over $\Q$, then each root $\xi$ satisfies
$\Q(G_{k,t}(\xi))=\Q(\xi)$.
\end{proposition}
\begin{proof}
Work in $\overline{\Q}_2$ with $v(2)=1$. By~\eqref{eq:P} and the
moment congruences in Proposition~\ref{prop:odd},
\[
 P(x)\equiv 1+x^d\equiv(1+x^{d/2})^2\pmod2.
\]
The leading and constant coefficients are units, so all roots are
units. Exactly two reduce to one since $d/2$ is odd. They are
distinct in characteristic zero by irreducibility.

For each root $\xi$ put $V(\xi)=(G_{k,t}(\xi)-(d+1)/3^d)/t$ as in
Proposition~\ref{prop:odd}. Stationarity gives
\[
 (t+3\xi)^d V(\xi)=
 \frac{B_d(t,\xi)+d\xi B_{d-1}(t,\xi)-(d+1)(\xi+t/3)^d}{t}.
\]
The leading powers of $\xi$ cancel. After division by $t$, the
lower terms from $d\xi B_{d-1}$ and the denominator correction
vanish modulo two since $d$ and $t$ are even. Each $F_j(t)/t$
for $j>0$ is odd, and $t+3\xi$ is a unit. Thus $V(\xi)$ is integral
at two and
\[
 \overline{V(\xi)}=1+\left(\frac{1+\bar\xi}{\bar\xi}\right)^d .
\]
Only the two roots reducing to one give residue one. If their values
differ, each occurs just once. Yet every conjugate value occurs
$[\Q(\xi):\Q(G_{k,t}(\xi))]$ times, by counting extensions of embeddings.
Thus separating this pair proves the field equality.

Let $\alpha,\beta$ be the images of this pair under
$z=(x-1)/(t+3x)$ from Section~\ref{sec:primevalue}. Both reduce to
zero and satisfy $C(z)=0$ by~\eqref{eq:mobius}. Modulo two,
$C(z)\equiv1+(1+z)^d$ has first nonzero term $z^2$.
By~\eqref{eq:mod4} and the calculation following it in
Lemma~\ref{lem:two}, $C(0)/2=P(1)/2\equiv t^2\Delta_{d-2}\equiv0\pmod2$.
Hence $v(\alpha),v(\beta)\ge1$, since a valuation strictly between
zero and one would make the quadratic term uniquely least.

Set $\delta=\beta-\alpha$ and write
\[
 C(\alpha+s)=s(s-\delta)\sum_{j\ge0}\lambda_j s^j .
\]
Monic division gives integral coefficients. The quotient reduces to
$(1+(1+s)^d)/s^2$, so $\lambda_0$ is a unit and $v(\lambda_1)>0$.
Integrating gives
\[
 \int_\alpha^\beta C(z)\,dz
 =-\delta^3\sum_{j\ge0}\frac{\lambda_j\delta^j}{(j+2)(j+3)} .
\]
In the sum the term at $j=0$ has valuation $-1$ and the term at
$j=1$ has greater valuation since $v(\delta)\ge1$. For $j\ge2$
only one denominator factor is even and $j+3<2^{j+1}$, so the
denominator has valuation at most $j$. These terms are integral.
The integral is therefore nonzero, giving $H(\alpha)\ne H(\beta)$
by~\eqref{eq:mobius}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Proposition~\ref{prop:positive} locates the maximum.
Sections~\ref{sec:translate} and~\ref{sec:primevalue} settle $k=5,6$,
and Proposition~\ref{prop:odd} settles $k=4,8,10,16$.
Lemma~\ref{lem:factors} gives irreducibility for $k=11,12$.
Proposition~\ref{prop:tworoots} recovers the field for $k=11$ and
the prime-degree argument of Section~\ref{sec:primevalue} does so
for $k=12$. For $d=2^a\ge4$, Eisenstein in Section~\ref{sec:power} gives
$[\Q(x_*):\Q]=d$. Under its $d$ embeddings into $\overline{\Q}_2$
the value $G_{k,t}(x_*)$ has $d$ distinct images by
Proposition~\ref{prop:power}. Hence it generates the whole field.
This also gives a second proof for $k=5$.
\end{proof}

\newpage
\section{Computational and Lean 4 verification}\label{sec:verify}
The companion checks the finite calculations exactly and tests selected
instances of the general arguments. All verification scripts and Lean~4
files are archived in the public companion repository
\href{https://github.com/Tchotchke/math-companions/tree/main/hypergraph-star-degrees}{\texttt{github.com/Tchotchke/math-companions}}
under the directory \texttt{hypergraph-star-degrees}. The proofs in
Parts~\ref{part:palettes} and~\ref{part:degree} use no numerical optimization.

\paragraph{Exact arithmetic.}
The command \texttt{./verify.sh} runs three Python files using only
the standard library. The original checks construct $N,\DD,\mathsf P$
from Stirling numbers. The independent file \texttt{verify\_ext.py}
recovers $F_n$ by comparing coefficients in
$A(z)F'(z)=te^zF(z)$ for $F(z)=A(z)^{t/2}$. It counts words in
the original coordinates for all 124 sign palettes with
$4\le k\le8$ and $r=5,7$, and checks the reversal orbit counts.

For Section~\ref{sec:small} the suite verifies the translations and
lower-end signs for $k=5,6$, the four even residue classes
modulo eight in the quartic obstruction and the polynomial and
integer gcds of Proposition~\ref{prop:odd}. It also verifies
$P_{8,2}(1/2)=-865/128$. It checks coefficient signs and the identity for $\mathsf P(t,1)$
at $4\le k\le34$ and even $2\le t\le64$, and the Eisenstein
congruences for $d=4,8,16,32$ at integers $1\le t\le64$.
These twelve values of $v_2(J_{d+1}(t))$ test the separation argument.
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
$d$ & $t=2$ & $t=4$ & $t=6$ & $t=24$\\
\midrule
4 & 16 & 22 & 16 & 28\\
8 & 93 & 121 & 93 & 149\\
16 & 440 & 560 & 440 & 680\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Residues and ranks.}
For Section~\ref{sec:factors}, \texttt{verify\_ext.py} uses a separate
binomial expansion of $(2e^z-1)^{t/2}$ to compute
\[
 F_n(t)=\sum_{j=0}^{t/2}(-1)^{t/2-j}\binom{t/2}{j}2^j j^n .
\]
It checks all classes modulo $121,25,9$ for $d=11,10,6$, respectively,
and both even classes modulo four for $d=10$. Even representatives
cover every class for odd moduli.

The residues of $N^i\DD^{d-1-i}$, $0\le i<d$, modulo $\mathsf P$
have rank $d$ over $\mathbb F_{1009}$ for $d=6,8,10,11,16$ with even
$2\le t\le32$ and for $d=32$ with $t=2,4,6,24$. Since $1009\nmid 1-2d$,
this certifies independence over $\Q$ for these 84 inputs only.

\paragraph{Independent determinant certificates.}
For $k=5,6$ the companion also proves $J_k(t)\ne0$ at all even
$t\ge2$ independently of the value arguments in Theorem~\ref{thm:C}.
Every coefficient of $J_k(v+t_0)$ through its actual degree is
strictly negative. The last column lists the signs at the earlier
even arguments $2,4,\ldots,t_0-2$.
\begin{center}
\begin{tabular}{@{}crrrrc@{}}
\toprule
$k$ & $dm_0$ & $\deg J_k$ & $t_0$ & Negative coefficients & Earlier signs\\
\midrule
5&60&54&14&55&$-,\,-,\,+,\,+,\,+,\,+$\\
6&120&110&6&111&$-,\,+$\\
\bottomrule
\end{tabular}
\end{center}
Both implementations use fraction-free elimination and the degree
bound in Lemma~\ref{lem:det}. The first uses~\eqref{eq:reduction}
and interpolates at $0,\ldots,dm_0$ before shifting. The second
uses the monic equation $-\omega^{d-1}\mathsf P(t,Y/\omega)$ in
$Y=\omega x$, reducing after each multiplication by $\omega^k N$
or $\omega^k\DD$ evaluated at $x=Y/\omega$. Column $j$ then has
the extra factor $\omega^{d-1-j}$, so one divides the determinant
by $\omega^{\binom d2}$. Interpolation starts at $t_0$ directly.
The coefficient of $v(v-1)\cdots(v-i+1)$ is the $i$th forward
difference at $t_0$ divided by $i!$. Both runs also evaluate all
earlier even arguments directly.

\paragraph{Further checks.}
The two cubic Runge examples test Laurent
cancellation and nonzero orbit products. For $4\le k\le8$ the code
checks discriminants, dimension inequalities, height estimates and
value determinants. The option \texttt{-{}-cutoff 7} evaluates an
upper bound for~\eqref{eq:threshold} by integer bit lengths.

For each $4\le k\le8$ the suite tests the 49 odd orders from 5 to 101
and the four orders $10^8+1,10^{12}+39,10^{30}+1,10^{100}+1$.
Each of these 265 instances has a prime witnessing both irreducibility
by Frobenius and independence of the value powers by modular row
reduction. The suite also checks selected prime-power congruences
and the closure and triangle identities for every sign sequence
through $k=8$.

\paragraph{Local comparisons.}
For $k=5,6$ the suite compares the five-cycle construction with a common
relative weight against $G_{k,t}(1)$, and checks 91 and 375 families
of two-row exchanges respectively by coefficient inequalities.
For those two uniformities and $r=5,7$ it tests every off-support
derivative for every sign choice, using dyadic brackets for $x_*$.
The four counts are $2{,}480$, $9{,}576$, $24{,}960$ and $134{,}400$,
a total of $171{,}416$. These are local or restricted comparisons. They leave
unrestricted small-order optimality open.

\paragraph{Formalized statements.}
With Lean and Mathlib 4.37.1, \texttt{./verify\_lean.sh} builds the
six modules in a fresh directory and runs \texttt{leanchecker} on
all six. It checks the axiom dependencies of 21 named results.
Only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} occur. The sources use neither \texttt{sorry}
nor \texttt{native\_decide}.
\begin{center}
\small
\begin{tabular}{@{}lp{.79\linewidth}@{}}
\toprule
Module & Scope of the formalization\\
\midrule
\texttt{Norm} & Integrality of $w/2$ and the algebraic-integer obstruction
in Lemma~\ref{lem:norm}.\\
\texttt{Binary} & The binary projection bound in Lemma~\ref{lem:binary},
including length zero.\\
\texttt{Signs} & The transformed comparison rule, the count $3j$ for
$j\ge1$ for every sign sequence, and the number of sign choices.\\
\texttt{Derivative} & The moment recurrence for a linear functional at
$t\ne0$, the quotient rule and the real derivative identities for
the explicit polynomials at $k=4,5,6$.\\
\texttt{Quartic} & Translation, irreducibility over $\Q$ for every
integer $t$, degree four and exclusion of rational roots and quadratic
splittings.\\
\texttt{Link} & Evaluation of that rational quartic in the real
derivative formula for $G_{5,t}$.\\
\bottomrule
\end{tabular}
\end{center}
The kernel replay covers the statements in the table. The unrestricted
classification, generic irreducibility, Runge estimates and general
determinant argument remain written proofs. The maximizer and
critical-value arguments in Section~\ref{sec:small} and the factor
tests in Lemma~\ref{lem:factors} are also outside Lean.

\newpage
\section{Open problems}\label{sec:open}
\paragraph{Effective optimality.}
For $k\ge5$, give an explicit threshold for the equality and
classification in Theorem~\ref{thm:A}. The arithmetic bound
\eqref{eq:threshold} controls the critical equation and the value.
The representative lists and the exclusion of two split rows still
use limiting arguments. In uniformity four the earlier bound is
$r\ge10^8$ for odd $r$~\cite[Theorem~B]{prior}.

\paragraph{Small stars.}
For which odd $r\ge5$ does the unrestricted density equal
$\max_{x\ge0}G_{k,r-3}(x)$? This is open even for uniformities
where Theorem~\ref{thm:C} settles the arithmetic at every such order. A global comparison has to allow
arbitrary avoiding palettes, including possible failures of the
large-order reduction to labels.

\paragraph{Arithmetic without exceptions.}
Proposition~\ref{prop:positive} gives a unique maximizer $x_*\in(0,1)$
for every $k\ge4$ and even $t\ge2$. Must $P_{k,t}$ always be
irreducible over $\Q$, with $G_{k,t}(x_*)$ of degree $k-1$?
Theorem~\ref{thm:C} answers both questions affirmatively for
$k=4,5,6,8,9,10,11,12,16,17$ and all $k=2^a+1$ with $a\ge2$.
At $k=7$, Lemma~\ref{lem:factors} and Proposition~\ref{prop:tworoots}
reduce the question to excluding rational roots of $P_{7,t}$ for
$t\equiv2\pmod3$. Apart from this remaining case, $k=13$ is the
first open uniformity. Theorem~\ref{thm:B} leaves a finite interval
for each $k$, already impractical to enumerate at $k=7$.

\end{document}